\documentclass[12pt,a4paper]{article}
\usepackage[inner=34mm,outer=34mm,top=32mm,bottom=33mm,headheight=16pt,footskip=14mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,tikz,fancyhdr}
\definecolor{ink}{RGB}{25,53,79}
\definecolor{sea}{RGB}{0,99,94}
\definecolor{rust}{RGB}{158,60,29}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Sharp Putinar degrees at transverse intersections},pdfauthor={David Ganz},pdfsubject={Products of constraints and the first missing face},pdfkeywords={Positivstellensatz, quadratic module, degree bound, moment hierarchy, sums of squares}}
\pdftrailerid{}
\newtheorem{main}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}
\newcommand{\eps}{\varepsilon}
\newcommand{\cH}{\mathcal H}
\newcommand{\cA}{\mathcal A}

\newcommand{\cL}{\mathcal L}
\newcommand{\cV}{\mathcal V}

\newcommand{\one}{\mathbf 1}
\newcommand{\sos}{\Sigma}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}

\newcommand{\inner}[2]{\langle #1,#2\rangle}
\newcommand{\tr}{\operatorname{tr}}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dd}{\,\mathrm d}

\newcommand{\T}{^{\mathsf T}}
\newcommand{\I}{\mathrm I}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}Sharp Putinar degrees\\[3pt]at transverse intersections\par}
\medskip
{\large\color{sea}Products of constraints and the first missing face\par}
\medskip
{\large David Ganz\par}
\smallskip
December 2026
\end{center}

\begin{abstract}
Let two polynomial inequalities meet transversally at a point where
all other inequalities are strict. In an Archimedean quadratic module
the least degree for representing their product plus $\eps$ is
$\Theta(\eps^{-1/4})$. This proves Conjecture~2 of Baldi and
Ko\v{c}vara. We give a local lower bound and a direct algebraic
upper bound.

More generally, allow the products indexed by a simplicial complex
on the active constraints. For an objective that is a product of
powers, retain the indices with odd powers. If their set is a face,
the product already has a certificate. Otherwise let $w$ be the least
sum of powers over a nonface in this set. The exact order of the
degree is $\eps^{-1/(2w)}$.

On the $k$-simplex, for the product of the $k$ coordinates
normalized to maximum one, the lower and upper limits of the
degree times $\eps^{1/4}$ both have order $\sqrt{k}$ as $k$
increases. This proves Conjecture~5.2 of Goel.

The lower bound holds even for uniform approximation by certificates
on a fixed neighborhood of the intersection. It follows from an
estimate for the lowest homogeneous part after taking square roots
of the normal coordinates. The same estimate gives sharp rates for
homogeneous matrix polynomials that are positive definite off the
origin but are not matrix sums of squares.
\end{abstract}

\medskip
\noindent\textbf{\color{ink}Two further consequences.}
For transverse generators $x,y$ with the other constraints strict
at their common zero, consider the effect of adding a linear term.
In an Archimedean module the least degree for
\[
                  xy+t(x+y)+\eps
\]
has order $\min\{t^{-1/2},\eps^{-1/4}\}$ as the two nonnegative
parameters approach zero. Thus the degree can diverge also for a
family with a common zero. The approximation bound also gives signed moment witnesses of bounded total variation localized near the intersection.

\clearpage
\tableofcontents

\section{Introduction}

Consider the problem of certifying $xy+\eps\ge 0$ on the part of the
unit disk in the first quadrant. An identity of the required kind is
\begin{equation}\label{eq:disk}
 xy+\eps=\sigma_0+x\sigma_1+y\sigma_2+(1-x^2-y^2)\sigma_3,
\end{equation}
where the $\sigma_j$ are sums of squares of real polynomials. If we
allow the additional generator $xy$, degree two suffices. Without it
the least degree grows like $\eps^{-1/4}$ as $\eps$ decreases to zero.

Two different facts determine this rate. Near the origin the
substitution $(x,y)=(u^2,v^2)$ turns the right hand side into a sum
of squares. The polynomials being squared have one of three parities
in $(u,v)$, namely even-even, odd-even or even-odd, after taking an
analytic square root of the strictly positive disk constraint. The
only monomial whose square is $u^2v^2$ has the fourth parity. A
polynomial of degree $D$ can resolve the resulting mismatch on a
scale of order $D^{-1}$ in the new coordinates. At that scale the
product has size $D^{-4}$.

For the opposite inequality one can separate each coordinate $x$
into a sum of squares and a term $x b(x)^2$ of size $O(D^{-2})$,
up to an exponentially small correction. In the product of these
decompositions only the term using both small factors presents a
difficulty. To dispose of it, one needs a polynomial certificate of
its smallness. A pointwise estimate would leave the original problem
of positive representation unsolved.

The first argument takes place near a single point. The second uses
global polynomial identities but has no regularity hypothesis. This
separation will let us change both the geometry of the domain and
the list of admissible products.

\subsection{The question of Baldi and Ko\v{c}vara}

Put $z=(z_1,\ldots,z_n)$ and let $\sos[z]$ be the cone of finite
sums of polynomial squares in $\R[z]$. For a list $h=(h_1,\ldots,h_s)$
set $h_0=1$ and write
\[
 K(h)=\{z\in\R^n:h_j(z)\ge 0,\ 1\le j\le s\}.
\]
The degree-$D$ part of the quadratic module is
\begin{equation}\label{eq:module}
 M_D(h)=\left\{\sum_{j=0}^s h_j\sigma_j:
 \sigma_j\in\sos[z],\quad \deg(h_j\sigma_j)\le D\right\}.
\end{equation}
Degree means total degree unless individual degrees are specified.
The bound
applies to the weighted squares. A zero term is always admissible.
Write $M(h)=\bigcup_{D\ge 0}M_D(h)$. We say the module is
Archimedean if $R-\sum_i z_i^2\in M(h)$ for some real $R$.
For a fixed polynomial $f$ define
\[
 d_h(f,\eps)=\min\{D\ge0:f+\eps\in M_D(h)\},
 \qquad\min\varnothing=+\infty.
\]

\begin{main}\label{thm:two}
Suppose $h_1(p)=h_2(p)=0$, their gradients at $p$ are independent,
and $h_j(p)>0$ for $j>2$. Then
\[
 d_h(h_1h_2,\eps)\ \ge\ c\eps^{-1/4}
 \qquad(0<\eps<\eps_0).
\]
If $M(h)$ is Archimedean, then
\[
 d_h(h_1h_2,\eps)\ \le\ C\eps^{-1/4}
 \qquad(0<\eps\le1).
\]
The upper estimate holds without any condition at $p$.
\end{main}

The constants in all asymptotic statements may depend on the
fixed data. Neither inequality imposes a global condition on the
intersections of the other boundary components. In particular, the
gradients of the active constraints may be dependent at other points.

Theorem~\ref{thm:two} gives the two sides of Conjecture~2 of
Baldi and Ko\v{c}vara \cite{BK}. They note that the upper bound
follows from earlier work and ask also for a direct proof. We
include one in Section~\ref{sec:binary}. The lower bound is the
part of the conjecture for which a general transverse intersection
poses a local problem.

\subsection{Which products have to be included?}

Fix $g_1,\ldots,g_k$ and auxiliary polynomials $b_1,\ldots,b_s$.
Let $\Delta$ be a collection of subsets of $[k]=\{1,\ldots,k\}$,
closed under taking subsets and containing the empty set and every
singleton. Its elements are called faces. Put
\[
 g_S=\prod_{i\in S}g_i,\qquad
 h_\Delta=\big((g_S)_{\varnothing\ne S\in\Delta},b_1,\ldots,b_s\big).
\]
The set of feasible points is independent of $\Delta$. The
truncations of the module can change considerably when one more
face is included.

For a vector $\alpha$ of nonnegative integer exponents set
\[
 f_\alpha=g^\alpha=\prod_i g_i^{\alpha_i},\qquad
 O_\alpha=\{i:\alpha_i\ \text{is odd}\}.
\]
If $O_\alpha\notin\Delta$, define
\begin{equation}\label{eq:w}
 w_\Delta(\alpha)=
 \min_{\substack{I\subseteq O_\alpha\\ I\notin\Delta}}
 \sum_{i\in I}\alpha_i.
\end{equation}
One may take the minimum over inclusion-minimal nonfaces since the
weights on $O_\alpha$ are positive.

\begin{main}\label{thm:face}
Suppose the $g_i$ vanish at $p$ with linearly independent gradients
and $b_j(p)>0$ for all $j$. Suppose $M(h_\Delta)$ is Archimedean.
If $O_\alpha\in\Delta$, then $f_\alpha\in M(h_\Delta)$ already.
Otherwise, with $w=w_\Delta(\alpha)$,
\[
 d_{h_\Delta}(f_\alpha,\eps)
       =\Theta\big(\eps^{-1/(2w)}\big).
\]
The upper bound uses only the Archimedean hypothesis. The lower
bound uses only the local hypotheses.
\end{main}

In the second case $f_\alpha$ has no exact representation. For
instance, if every proper subproduct is allowed and the missing
product is $g_1\cdots g_k$, the exponent is $1/(2k)$. If only the
individual constraints are allowed the exponent for the very same
polynomial is $1/4$ for all $k\ge2$.

For nonsquarefree products, reducing exponents modulo two suffices
to test membership at zero margin under the hypotheses of the
theorem. It does not determine the approximation rate. With only
singletons, the two polynomials $g_1g_2$ and $g_1^3g_2^5$ have
degrees of certification of orders $\eps^{-1/4}$ and $\eps^{-1/16}$,
respectively. Multiplying the first polynomial by a square can
therefore change its exponent considerably.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.88]
\foreach \x/\lab/\ex in {0/{singletons}/{1/4},5.1/{all pairs}/{1/6},10.2/{full product}/{0}}{
\begin{scope}[xshift=\x cm]
\coordinate (a) at (-1.32,0);
\coordinate (b) at (1.32,0);
\coordinate (c) at (0,2.1);
\ifdim \x pt>8pt
\fill[sea!16] (a)--(b)--(c)--cycle;
\fi
\ifdim \x pt>1pt
\draw[sea,very thick] (a)--(b)--(c)--cycle;
\fi
\foreach \p/\i in {a/1,b/2,c/3}{
\fill[ink] (\p) circle (3pt);
}
\node[below=4pt,ink] at (a) {$1$};
\node[below=4pt,ink] at (b) {$2$};
\node[above=4pt,ink] at (c) {$3$};
\node[ink] at (0,-1.0) {\small \lab};
\node[rust] at (0,-1.7) {$\gamma=\ex$};
\end{scope}}
\end{tikzpicture}
\caption{For $g_1g_2g_3$, the degree is of order $\eps^{-\gamma}$.
An edge adds the product of its endpoints as a generator. Filling
the triangle adds the triple product.}
\label{fig:triangle}
\end{figure}

\subsection{An approximation statement}

There is a choice of error norm implicit in a positive margin.
One adds a constant and then asks for an exact identity. We will
also allow a variable error of either sign, measured only on a
fixed compact neighborhood inside the feasible region.

\begin{main}\label{thm:approx}
Under the hypotheses of Theorem~\ref{thm:face}, let $O_\alpha$
be a nonface. For any compact $E\subset K(h_\Delta)$ containing
a relative neighborhood of $p$ in $K(h_\Delta)$,
\begin{equation}\label{eq:approx}
 \inf_{P\in M_D(h_\Delta)}
       \norm{P-f_\alpha}_{E}=\Theta(D^{-2w}).
\end{equation}
Here $\norm{\cdot}_E$ is the uniform norm. The lower bound remains
valid with no Archimedean assumption.
\end{main}

A polynomial approximant in \eqref{eq:approx} can be very large away
from $E$. The proof will extract high-order Taylor information from
its restriction to a small set inside $E$. The lower bound holds
even with arbitrarily many squares and with their coefficients
chosen afresh for each $D$.

\subsection{Related results and scope}\label{sec:literature}

Putinar's Positivstellensatz \cite{Put} gives membership of every
strictly positive polynomial on a nonempty basic closed set in its
Archimedean module. Its truncated versions underlie the lower
bounds in polynomial optimization introduced by Lasserre
\cite{Las}. The distinction between a quadratic module and the
preordering, which admits all squarefree products of generators,
is especially visible at a zero of the objective. For the
qualitative role of local structure in exact representation see
Scheiderer \cite{Sch}. In the present problem the zero set can
include whole faces.

Baldi and Slot \cite{BS} obtained a degree lower bound of order
$\eps^{-1/8}$ for $(1-x^2)(1-y^2)+\eps$ on the square with the two
quadratic generators. Taveira Blomenhofer et al.\
\cite[Theorems 2.10 and 2.12]{BGH} obtained the sharp exponent
$1/4$ in that example. Their Remark~2.13 records the question for
transversally intersecting generators. They also establish a
fourth-power upper error rate under a global linear independence
constraint qualification in the Archimedean setting. The
higher-product descriptions of Theorem~\ref{thm:face} usually
violate this qualification at the point under study, since the
gradient of an active product can vanish.

Goel \cite[Theorems 1.1 and 1.2]{Goel} proves sharp lower bounds
at simplex corners and for two intersecting balls, and formulates
the two-generator lower bound in Conjecture~5.1. This case follows
from Theorem~\ref{thm:two}. The univariate substitution
by a square and the control of tuples of square roots are important
in those arguments. Our method uses a simultaneous substitution in
the normal coordinates. Taylor truncation in a fixed complex
neighborhood permits us to keep the degree scale even for curved
boundaries. The direct argument in Section~\ref{sec:elementary}
exhibits the coefficient that forces the estimate in the squarefree
case.

The distinction between bounds for arbitrary positive polynomials
and bounds for a fixed element of a preordering is essential. The
general upper bounds and lower examples in \cite{BGH,ZG} address
positivity margins across much larger classes. Our constructive
estimate for products works with any fixed Archimedean description.
It gives better exponents when the presentation includes all
products up to a specified size greater than one. It gives no corresponding improvement for
an arbitrary nonnegative polynomial.

In the interior of the feasible region the obstruction we use
is failure of a homogeneous polynomial to be a sum of squares.
The Motzkin and Choi--Lam examples in \cite[Section 2.3]{BGH}
are important precedents. We derive a general estimate using the
distance of the initial form from a finite-dimensional cone, then
combine it with a radial construction. For strictly positive forms
on the sphere the algebraic input is the denominator phenomenon
of Reznick \cite{Rez}. We give the version needed for matrices
by the polynomial kernel method, as in Fang and Fawzi \cite{FF}.

\subsection{Proof organization}

Sections~\ref{sec:calculus}--\ref{sec:upper} construct the upper
certificates. They can be read independently of the lower bounds.
Sections~\ref{sec:charts} and \ref{sec:elementary} prove the
squarefree obstruction. Sections~\ref{sec:jets}--\ref{sec:weight}
give the more general local estimate and complete the proofs of
Theorems~\ref{thm:face} and \ref{thm:approx}. The remaining sections
treat applications to optimization, variations in the objective,
matrix polynomials and individual degree budgets.
Section~\ref{sec:simp} proves Goel's conjecture on the dimension
dependence of the normalized coordinate product.

\section{Degree bookkeeping in a quadratic module}\label{sec:calculus}

We collect the facts about one variable and products that will
be used to give explicit degree bounds. It is convenient to keep
track of a certificate for both signs of a polynomial. This avoids
a closure assumption on the product of two elements of a module.

\subsection{Squares and scalar bounds}

We abbreviate $M_D(h)$ to $M_D$ when the generators are fixed.
The elementary multiplication rule is
\begin{equation}\label{eq:mul}
 A\in M_D,\quad S\in\sos[z],\quad\deg S\le L
       \quad\Longrightarrow\quad SA\in M_{D+L}.
\end{equation}
Indeed the product of two sums of squares is a sum of squares of
the pairwise products. A second rule concerns the degrees inside a
single sum of squares. If $\sigma=\sum q_\ell^2$ is nonzero and
$d=\max\deg q_\ell$, then $\deg\sigma=2d$. The homogeneous terms
of degree $2d$ are a sum of squares, one of them nonzero. Thus
cancellation of the entire top degree is impossible over $\R$.
These observations remain valid for restrictions to affine spaces,
with the degrees taken after restriction.

\begin{lemma}\label{lem:bounded}
If $M$ is Archimedean, every fixed polynomial $v$ has a constant
$A>0$ for which $A^2-v^2\in M$. In particular $A\pm v\in M$.
\end{lemma}
\begin{proof}
Constants and the variables have the asserted square bounds. If
$A^2-u^2$ and $B^2-v^2$ belong to the module, use
\begin{align*}
 A^2B^2-u^2v^2&=B^2(A^2-u^2)+u^2(B^2-v^2),\\
 2A^2+2B^2-(u+v)^2
 &=2(A^2-u^2)+2(B^2-v^2)+(u-v)^2.
\end{align*}
Negation preserves the bound. Induction on a polynomial expression
now proves the first assertion. Increasing the constant if necessary
makes it positive. For the second assertion use
\[
 2A(A\pm v)=(A\pm v)^2+(A^2-v^2).
\]
\end{proof}

For every fixed generator $g$ we can therefore choose $L>0$ such
that
\begin{equation}\label{eq:normalize}
 t=g/L\in M,\qquad 1-t\in M.
\end{equation}
The choice provides actual finite certificates. Only their degrees
enter the constants below. All rescalings of generators by positive
numbers preserve membership and the degree of certificates.

\subsection{A one-variable substitution rule}

The following elementary version of interval positivity suffices.
It costs at most a constant factor in the degree. We give the proof
because later polynomials on the interval will depend on the
desired accuracy.

\begin{lemma}\label{lem:univariate}
Suppose $t$ is a fixed polynomial with the two certificates in
\eqref{eq:normalize}. There is a constant $C$ such that for every
univariate polynomial $Q$ of degree at most $l$, nonnegative on
$[0,1]$,
\[
                     Q(t)\in M_{C(l+1)}.
\]
The same assertion holds uniformly for a family of $t$ of bounded
degree if the degrees of the two certificates are uniformly bounded.
\end{lemma}

\begin{proof}
First work in a formal variable $x$. We claim that $Q$ is a sum
of squares times $1,x,1-x,x(1-x)$, with weighted degrees at most
$l$. The zero polynomial needs no proof. Factor a nonzero
polynomial over the reals. Roots in $(0,1)$ have even multiplicity.
A pair of nonreal conjugate roots gives a monic quadratic which is
a sum of two squares. Orient each remaining linear factor to be
nonnegative on the interval. It has the form $x+a$ or $(1-x)+a$
with $a\ge0$, after absorbing positive scalars. The remaining
constant is positive by evaluation at an interior nonroot.

Expand the product of the resulting representations. Collect even
powers of $x$ and $1-x$ into the squares, leaving just the four
listed weights. This step preserves the degree bound. In particular
it also proves, by omitting all interval factors, that every
globally nonnegative univariate polynomial is a sum of squares.

On substitution we can represent the fourth weight by
\begin{equation}\label{eq:interval}
 t(1-t)=t(1-t)^2+(1-t)t^2.
\end{equation}
Each weight now has a certificate of bounded degree. Each square
multiplier has degree at most $l\deg t$ after substitution for
nonconstant $t$. Applying \eqref{eq:mul} proves the estimate.
For constant $t$ the same proof works with degree cost zero for
the substituted multipliers, including if the module is improper.
\end{proof}

This proof uses multiplication of the two formal interval weights
only in the univariate ring. We do not use the corresponding
multiplication rule for different coordinates. For instance, from
$t_1,t_2\in M$ and $1-t_i\in M$ it need not follow that $t_1t_2$
belongs to $M$. It is precisely this implication that fails in
\eqref{eq:disk}.

\subsection{Products with certified absolute bounds}

\begin{definition}
A square bound $B>0$ for $v$ at degree $l$ means
$B^2-v^2\in M_l$ and $2\deg v\le l$, with the degree condition
automatic for the zero polynomial.
\end{definition}

The explicit degree requirement is convenient for constant and
degenerate terms. It costs nothing when the bound is obtained by
Lemma~\ref{lem:univariate} with the degree of the univariate square
included in the budget.

\begin{lemma}\label{lem:prod}
Let $B_i$ be square bounds at degrees $l_i$ for $v_i$, $1\le i\le r$.
Set $V=\prod_i v_i$ and $B=\prod_i B_i$. Then
\[
        B^2-V^2\in M_{\sum l_i},\qquad
        B\pm V\in M_{\sum l_i}.
\]
\end{lemma}
\begin{proof}
The telescoping formula
\[
 B^2-V^2=\sum_{i=1}^r
    \left(\prod_{j<i}v_j^2\right)(B_i^2-v_i^2)
    \left(\prod_{j>i}B_j^2\right)
\]
uses a square multiplier in each term. The degree is bounded by
$\sum_{j\le i}l_j$ in the $i$th term. The identity
$2B(B\pm V)=(B\pm V)^2+B^2-V^2$ completes the proof.
\end{proof}

Thus if $Q_i$ are bounded by $B_i$ on $[0,1]$, and the $t_i$
have fixed certificates as in \eqref{eq:normalize}, we can
represent
\begin{equation}\label{eq:box}
             \prod_i B_i\ \pm\ \prod_i Q_i(t_i)
\end{equation}
in degree at most $C\sum_i(1+\deg Q_i)$. Apply
Lemma~\ref{lem:univariate} to $B_i^2-Q_i^2$. The constants are
independent of the $B_i$. They may tend to zero, which will be
important for the correction terms.

\begin{remark}\label{rem:positive}
We shall use positive real upper bounds even for identically zero
terms. This is just to make the displayed division by $2B$
legitimate. A vanished term may equally be omitted from the sum.
\end{remark}

\section{A direct certificate for two factors}\label{sec:binary}

For two constraints there is a short construction
which requires no correction at infinity. In the next section
we modify it to exploit additional products. Both constructions
use polynomials that equal one at an endpoint and decay away
from it.

\subsection{The endpoint polynomials}

For $N\ge1$ let $U_{N-1}$ be the Chebyshev polynomial of the
second kind, defined by $U_0=1$, $U_1(x)=2x$ and
$U_{j+1}=2xU_j-U_{j-1}$. The sine addition formula gives
\[
 U_{N-1}(\cos\theta)=\frac{\sin(N\theta)}{\sin\theta}
 \quad(0<\theta<\pi).
\]
At $1$ its value is $N$. Consequently
\begin{equation}\label{eq:U}
 |U_{N-1}(x)|\le
       \min\{N,(1-x^2)^{-1/2}\},\qquad -1<x<1.
\end{equation}
The first bound follows by writing the sine quotient as a sum
of $N$ unit complex numbers. For $x=\cosh v>1$, the corresponding
sum of $N$ real exponentials has mean at least one by symmetry
and the arithmetic-geometric mean inequality. Thus
$U_{N-1}(x)\ge N$ for $x\ge1$.

\begin{lemma}\label{lem:two-cut}
There are real polynomials $A_N,R_N$ of degrees at most $2N$
satisfying
\begin{align}
 x&=A_N(x)+R_N(x),\label{eq:binarysplit}\\
 A_N&\in\sos[x],\qquad
 R_N(x)=x(1-x)\left(\frac{U_{N-1}(1-2x)}{N}\right)^2,\notag\\
 0&\le R_N(x)\le(4N^2)^{-1}\qquad (0\le x\le1).\notag
\end{align}
\end{lemma}

\begin{proof}
Put $b=U_{N-1}(1-2x)/N$. From \eqref{eq:U},
$|b|\le1$ on $[0,1]$, and $4x(1-x)b^2\le N^{-2}$ there.
This proves the bound for $R_N$ and shows that
$A_N=x(1-(1-x)b^2)$ is nonnegative on this interval. For $x>1$
the parenthesis is positive. For $x<0$ it is nonpositive since
$b\ge1$. Hence $A_N$ is globally nonnegative. Real factorization
as in Lemma~\ref{lem:univariate} gives the asserted sum of squares.
\end{proof}

There is a useful feature of this formula. The product $x(1-x)$
is represented at fixed cost by \eqref{eq:interval}. Thus $R_N(t)$
has a representation using only the two interval certificates and
one square of degree at most $2(N-1)\deg t$.

\subsection{The fourth power}

Choose normalizations $t_i=h_i/L_i$ as in \eqref{eq:normalize} for
$i=1,2$, and put $A_i=A_N(t_i)$ and $R_i=R_N(t_i)$.
Expanding while keeping the last term separate gives
\begin{equation}\label{eq:binaryexp}
 t_1t_2+\frac{1}{16N^4}
   = A_1A_2 + A_1R_2 + A_2R_1
     +\left(R_1R_2+\frac{1}{16N^4}\right).
\end{equation}
The first term is a sum of squares. The next two have module
certificates by \eqref{eq:mul}. For the last term the interval
bounds in Lemma~\ref{lem:two-cut} give exactly the two square
bounds $B_1=B_2=1/(4N^2)$ needed in Lemma~\ref{lem:prod}.
Consequently \eqref{eq:binaryexp} is in $M_{C N}$ for some
fixed $C$.

Multiplying by $L_1L_2$ and taking
\[
 N=\left\lceil\left(\frac{L_1L_2}{16\eps}\right)^{1/4}
            \right\rceil
\]
makes the resulting constant at most $\eps$. Adding the remaining
nonnegative constant gives the upper assertion of
Theorem~\ref{thm:two}.

\begin{remark}
The conclusion applies more generally to the product of any two
fixed elements $u,v$ of an Archimedean module. Indeed we used
only fixed certificates for $t_i$ and $1-t_i$. A certificate for
$L_i-u$ or $L_i-v$ is supplied by Lemma~\ref{lem:bounded}. Thus
one can replace $h_1,h_2$ throughout this construction by $u,v$.
\end{remark}

\subsection{A degree budget from supplied bounds}

Suppose $\deg t_i\le d$ with $d\ge1$ and the four interval
certificates have degrees at most $b$. The certificate of
$t_i(1-t_i)$ in \eqref{eq:interval} then has degree at most
$b+2d$. Consequently $R_i$ has a certificate of degree at most
$b+2Nd$ and the middle terms in \eqref{eq:binaryexp} have
degree at most $b+4Nd$.

In a square bound $B_i^2-R_i^2$, the univariate degree is at most
$4N$. The proof of Lemma~\ref{lem:univariate} therefore gives a
budget of $b+(4N+2)d$. With both factors the product lemma gives,
for instance,
\[
     t_1t_2+(16N^4)^{-1}\in M_{2b+(8N+4)d}.
\]
This explicit estimate is useful if the Archimedean witnesses
come with a known degree. It makes no claim of optimizing the
coefficient of $N$.

For \eqref{eq:disk} the disk constraint gives
$1-x^2=(1-x^2-y^2)+y^2$ and likewise for $y$. The formula
\[
                2(1-x)=(1-x)^2+1-x^2
\]
provides $b=2$ with $t_1=x,t_2=y,d=1$. This illustrates why
the global construction need not know the shape of the intersection
near a minimizer.

\section{A degree bound indexed by missing products}\label{sec:upper}

To use a face $\{i,j\}\in\Delta$, we need a small term involving
the original generator $g_i$ multiplied by a sum of squares. A
small element of the entire module is insufficient. For example,
multiplying two copies of the residual in \eqref{eq:binarysplit}
leaves the factor $(1-t_i)(1-t_j)$, for which we have no certificate
with the weight $t_it_j$. We first remove these extra factors.

\subsection{A corrected splitting}

\begin{lemma}\label{lem:power}
For every odd integer $a>0$ and every $N\ge1$ there are three real
univariate polynomials of degree at most $8aN$ such that
\begin{equation}\label{eq:powersplit}
 x^a=S_{a,N}(x)+V_{a,N}(x)-E_{a,N}(x).
\end{equation}
The polynomials $S_{a,N}$ and $E_{a,N}$ are sums of squares, and
$V_{a,N}$ is $x$ times a square. On $[0,1]$ we have
\begin{equation}\label{eq:powerest}
 0\le S_{a,N}\le 2,\quad
 0\le V_{a,N}\le (4/3)^a N^{-2a},\quad
 0\le E_{a,N}\le 2^{-8aN}.
\end{equation}
\end{lemma}

\begin{proof}
Use the polynomial
\[
 b_N(x)=N^{-1}U_{N-1}(1-x/2)
\]
and put
\[
 V_{a,N}(x)=x^a b_N(x)^{2a},\qquad E_{a,N}(x)=(x/2)^{8aN}.
\]
Since $a$ is odd, we have
\[
            V_{a,N}=x\left(x^{(a-1)/2}b_N^a\right)^2.
\]
The argument $1-x/2$ ranges from $1$ to $-1$ as $x$ ranges from
$0$ to $4$. In particular $|b_N|\le1$ there. For $0<x\le1$,
\[
 x b_N(x)^2\le\frac{x}{N^2(1-(1-x/2)^2)}
             =\frac1{N^2(1-x/4)}\le\frac4{3N^2}.
\]
This gives the required bound for $V_{a,N}$, also at zero.

It remains to show that
\[
           S_{a,N}(x)=x^a(1-b_N(x)^{2a})+E_{a,N}(x)
\]
is nonnegative on the entire line. For $x<0$, $b_N(x)\ge1$, so
both factors in the first term are nonpositive. On $[0,4]$ use
$|b_N|\le1$. For $x\ge4$, the Chebyshev recurrence gives
\[
                     |U_j(1-x/2)|\le x^j.
\]
This holds for $j=0,1$, and the induction step follows from
$(x-2)x^j+x^{j-1}\le x^{j+1}$. It implies
\[
              V_{a,N}(x)\le x^{a+2a(N-1)}
                    \le x^{4aN}\le (x/2)^{8aN}.
\]
Indeed $x/2\ge\sqrt x$ in this region. Thus $S_{a,N}$ is globally
nonnegative and hence a sum of squares. On $[0,1]$ it is bounded
above by $x^a+E_{a,N}\le2$. The degree bounds follow at once.
\end{proof}

The minus sign of the correction in \eqref{eq:powersplit} is
essential. The correction enforces positivity where the Chebyshev
polynomial grows. Its exponential smallness on the interval makes
it possible to cover every product containing it by \eqref{eq:box}.

\subsection{Products that already have representations}

We formulate the construction for a module in which some of the
useful products may themselves have long but fixed proofs.

\begin{proposition}\label{prop:abstract}
Fix an Archimedean quadratic module with a finite presentation $h$.
Let $v_1,\ldots,v_k$ be polynomials such that for each $S\in\Delta$,
\[
                          \prod_{i\in S}v_i\in M(h).
\]
For every $\alpha\in\N_0^k$ with $O_\alpha\notin\Delta$, there are
constants $A,B>0$ such that for every integer $N\ge1$,
\begin{equation}\label{eq:abstract}
               v^\alpha+A N^{-2w_\Delta(\alpha)}
                        \in M_{\lceil BN\rceil}(h).
\end{equation}
If $O_\alpha\in\Delta$ then $v^\alpha\in M(h)$.
\end{proposition}

\begin{proof}
Fix representations of the face products. The last claim follows
by writing
\[
 v^\alpha=\left(\prod_i v_i^{\lfloor\alpha_i/2\rfloor}\right)^2
                         \prod_{i\in O_\alpha}v_i.
\]
For the estimate choose $L_i>0$ so that $t_i=v_i/L_i$ satisfies
\eqref{eq:normalize}. This is possible since all singletons are
faces. The rescaling preserves the face certificates. It suffices
to prove \eqref{eq:abstract} for $t$ and multiply the result by
$\prod_i L_i^{\alpha_i}$.

Keep $t_i^{\alpha_i}$ as a square for each even exponent, including
zero. For each $i\in O_\alpha$ apply Lemma~\ref{lem:power} with
$a=\alpha_i$. The terms in the expansion have the form
\begin{equation}\label{eq:IJ}
 (-1)^{|J|}
 \prod_{i\notin O_\alpha}t_i^{\alpha_i}
 \prod_{i\in I}V_i
 \prod_{i\in J}E_i
 \prod_{i\in O_\alpha\setminus(I\cup J)}S_i,
\end{equation}
where $I,J$ are disjoint subsets of $O_\alpha$ and the letters
denote the univariate polynomials evaluated at $t_i$.

\smallskip
\noindent\emph{No correction and a face.}
If $J=\varnothing$ and $I\in\Delta$, the term is $\prod_{i\in I}t_i$
times a sum of squares. Its representation has degree at most $C_1N$
using the fixed certificate of the product. The constant absorbs
the degrees of the even powers as well.

\smallskip
\noindent\emph{No correction and a nonface.}
If $J=\varnothing$ and $I\notin\Delta$, multiply the individual
bounds in \eqref{eq:powerest}, using $1$ for each even power.
The result is at most
\[
                 C_2 N^{-2\sum_{i\in I}\alpha_i}
                   \le C_2 N^{-2w_\Delta(\alpha)}.
\]
By \eqref{eq:box}, adding this last constant to the term gives an
element of $M_{\lceil C_3N\rceil}$. One first uses the exact product
of the bounds, then adds the remaining nonnegative constant.

\smallskip
\noindent\emph{At least one correction.}
If $J\ne\varnothing$ then the product of the bounds is at most
$C_4 2^{-8N}$, since all exponents in a correction are positive.
The sign in \eqref{eq:IJ} is covered by the two choices of sign
in \eqref{eq:box}. Adding $C_4 2^{-8N}$ therefore suffices at
degree $O(N)$. For fixed $w$, $\sup_{N\ge1}N^{2w}2^{-8N}$ is
finite.

There are $3^{|O_\alpha|}$ terms, independently of $N$. Add the
representations, take the largest of their degree bounds, and
increase the constant error to $A N^{-2w_\Delta(\alpha)}$.
\end{proof}

Taking $v_i=g_i$ and $N=\lceil(A/\eps)^{1/(2w)}\rceil$ proves the
upper half of Theorem~\ref{thm:face}. Taking $N=\lfloor D/B\rfloor$
for large $D$ proves the upper half of Theorem~\ref{thm:approx}.
The exponent vector is fixed. The constants may depend on that
vector and on the entire presentation.

\subsection{Consequences for preorderings}

The preceding construction controls sums of weighted products as
well. We state the consequences now to distinguish these upper
bounds from the equalities of orders proved later.

\begin{corollary}\label{cor:sosweight}
Let $v_i,\Delta,h$ satisfy Proposition~\ref{prop:abstract}. Suppose
\[
             f=\sum_{\alpha\in A}\sigma_\alpha v^\alpha,
                 \qquad \sigma_\alpha\in\sos[z],
\]
with $A$ finite. Discard the terms with zero multiplier and the
terms whose odd set is a face when computing
$w_*=\min_\alpha w_\Delta(\alpha)$. If no terms remain, $f\in M(h)$.
Otherwise $d_h(f,\eps)=O(\eps^{-1/(2w_*)})$.
\end{corollary}

\begin{proof}
For a summand with $w_\Delta(\alpha)=w$, multiply
\eqref{eq:abstract} by $\sigma_\alpha$. Choose a fixed $C_\alpha$
with $C_\alpha-\sigma_\alpha\in M(h)$ and add
$A_\alpha N^{-2w}(C_\alpha-\sigma_\alpha)$, where $A_\alpha$ is
the constant in \eqref{eq:abstract}. This replaces the polynomial
error by the constant $A_\alpha C_\alpha N^{-2w}$ and costs at most
a fixed increase in the degree. Sum the resulting identities.
\end{proof}

\begin{corollary}\label{cor:conversion}
For an Archimedean $M(h)$ every fixed element $f$ of the
preordering generated by $h$ satisfies
\[
                        d_h(f,\eps)=O_f(\eps^{-1/4}).
\]
If all products of at most $r-1$ distinct generators have
representations in the module, for some $r\ge2$, the bound is
$O_f(\eps^{-1/(2r)})$.
\end{corollary}

\begin{proof}
Use a fixed preordering representation. Take $\Delta$ to consist of
all sets of size less than $r$. Each missing squarefree product has
weight $r$. If there is no missing product the assertion follows at
fixed degree.
\end{proof}

The first assertion can also be recovered from the hypercube
bound in \cite[Theorem 2.10]{BGH}. Here is the reduction, which
clarifies the difference between that argument and the weighted
estimate. Normalize the generators to $t_i$ as in
\eqref{eq:normalize}. In the auxiliary cube variables $X_i$, the
polynomial $2^{-|S|}\prod_{i\in S}(1+X_i)$ is nonnegative. A certificate for
this polynomial plus $\eps$ on the cube with generators $1-X_i^2$
pulls back along $X_i=2t_i-1$. Each weight becomes $4t_i(1-t_i)$
and has a fixed certificate by \eqref{eq:interval}. This gives a
degree cost linear in that of the cube certificate. The estimate
for a sum of such terms follows by absorbing the multipliers as
above. This method gives a common fourth-root bound, without using
the set of available higher products.

\subsection{Uniformity over multiplier families}

Suppose the exponent list $A$ is fixed, and the degrees and
coefficient norms of the sums of squares $\sigma_\alpha$ in
Corollary~\ref{cor:sosweight} are bounded. The resulting rate holds
uniformly, with $w_*$ computed from the whole list, ignoring only
faces.

Indeed, fix the monomial basis $z^\gamma$ up to the degree bound
and choose $C_\gamma\pm z^\gamma\in M(h)$ by
Lemma~\ref{lem:bounded}. For the coefficients $c_\gamma$ of any
multiplier, add the fixed certificates with the appropriate sign,
scaled by $|c_\gamma|$. This represents
\[
                \sum_\gamma |c_\gamma|C_\gamma-\sigma_\alpha
\]
at bounded degree. The scalar is uniformly bounded. This is the
uniform input required by the preceding proof.

If the $v_i$ are strictly positive on a common closed ball with
interior, a uniform bound on the objectives there gives the needed
coefficient bounds for fixed multiplier degrees. Each summand is
nonnegative on the ball and bounded above by the objective. Each
product $v^\alpha$ has a positive minimum. Thus every
$\sigma_\alpha$ is uniformly bounded on the ball, and equivalence
of norms in a fixed-degree polynomial space gives the assertion.

\section{Local coordinates and polynomial approximation}\label{sec:charts}

We turn to lower bounds. Our eventual aim is a local test for the
first nonzero Taylor term of a polynomial or a polynomial matrix.
We first isolate the analytic estimate needed to treat curved
boundaries. All vector norms in the proof are Euclidean, with
complexification when evaluating holomorphic functions. Matrix
tuples use their Euclidean entry norm, also called the Frobenius
norm. Constants in the estimates will be independent of the length
of a tuple.

\subsection{A slice and its coordinates}

Let $L$ be a real affine space of dimension $d$ through a point
$p$. Use affine coordinates to identify $L$ with $\R^d$.
Assume that $g_1,\ldots,g_k$ vanish at $p$ and have independent
differentials on $L$. Complete their differentials to a basis by
linear functions of $z-p$. On $L$ this gives a polynomial map
\[
       \Psi(z)=(g_1(z),\ldots,g_k(z),y_1(z),\ldots,y_{d-k}(z))
\]
with nonsingular derivative at $p$ and $\Psi(p)=0$. By the
holomorphic inverse function theorem its complexification admits a
holomorphic inverse $\phi$ near zero. Conjugation and uniqueness
of the inverse show that it is real on real arguments. Write
\begin{equation}\label{eq:chart}
 \Phi(u,y)=\phi(u_1^2,\ldots,u_k^2,y),\qquad v=(u,y).
\end{equation}
The variables $u$ are square roots of normal coordinates. We
retain ordinary coordinates in the remaining directions. If $k=0$
we take $\Psi$ affine. When $k=d$ we omit $y$. We always take
$d\ge1$.

For the simplest use assume, on $L$ near $p$, that each nonzero
restricted generator has the form
\begin{equation}\label{eq:unit}
                h_j=a_j\prod_{i\in S_j}g_i
\end{equation}
where $a_j$ is real analytic, $a_j(p)>0$ and $S_j\subseteq[k]$.
This includes $h_0=1$. After shrinking the complex neighborhood,
each $a_j\circ\phi$ admits a holomorphic square root positive at
zero. We use the notation $u_S=\prod_{i\in S}u_i$.
For each tuple of polynomial multipliers $q_j=(q_{j\ell})_\ell$
define
\begin{equation}\label{eq:Fj}
 F_j(v)=u_{S_j}\sqrt{a_j(\Phi(v))}\,q_j(\Phi(v)).
\end{equation}
On a small real cube $C_a=[-a,a]^d$,
\[
       \left(\sum_j h_j\sum_\ell q_{j\ell}^2\right)\circ\Phi
                          =\sum_j\norm{F_j}^2.
\]
Every component of $F_j$ is odd in $u_i$ for $i\in S_j$ and
even in $u_i$ for $i\notin S_j$. No restrictions are imposed on
its parity in $y$.

Two geometric details will be used repeatedly. First, we may take
$L$ of dimension $k$ whenever the active gradients are independent
in the ambient space, by choosing a nonsingular minor of the
Jacobian. Restriction of any representation to $L$ preserves
its identity and can only decrease its degrees. Second, the image
of $C_a$ contains a closed affine box $B\subset L$ with nonempty
interior on which all the nonzero generators are strictly positive.
Indeed, take an interior point with $0<u_i<a$ and $y=0$. The
Jacobian of $\Phi$ there is nonsingular, and all the factors in
\eqref{eq:unit} are positive there. Choose a small box in the open
image. It may be chosen inside any prescribed relative neighborhood
by first decreasing $a$.

\subsection{Controlling polynomials on a complex box}

\begin{lemma}\label{lem:complex}
Let $B\subset\R^d$ be a fixed closed box with nonempty interior
and $K\subset\C^d$ bounded. There exist $C,c>0$ depending only on
these data such that for every polynomial tuple $q$ of degree at
most $D$,
\[
                 \sup_K\norm{q}\le C e^{cD}\sup_B\norm{q}.
\]
\end{lemma}
\begin{proof}
Rescale $B$ to $[-1,1]^d$. Expand the tuple in products of the
Chebyshev polynomials of the first kind, defined by
$T_l(\cos\theta)=\cos(l\theta)$. Orthogonality on $[0,\pi]$ in
each coordinate expresses each vector coefficient as an integral
of the vector $q(\cos\theta_1,\ldots,\cos\theta_d)$ against a scalar
weight of $L^1$ norm at most $2^d$. Consequently its norm is at
most $2^d\sup_B\norm q$, with no dimensional factor from the target
space.

On a fixed bounded disk each $T_l$ is bounded in modulus by $A^l$
for some $A>1$, by the recurrence $T_{l+1}=2xT_l-T_{l-1}$. There
are at most $(D+1)^d$ products in the expansion, each bounded by
$A^{dD}$ on the rescaled $K$. Absorbing the polynomial factor
proves the estimate.
\end{proof}

The exponential loss here is harmless. We will use a Taylor
approximation on a smaller cube whose degree is a sufficiently
large constant multiple of $D+1$. The loss and the gain are
exponential in the same degree parameter.

\begin{lemma}\label{lem:taylor}
Suppose a vector-valued function $F$ is holomorphic on a
neighborhood of the complex polydisk of radius $4a$ and has norm
at most $C_0 e^{c_0 D}$ there. Let $A_N$ be its Taylor polynomial
retaining the powers of each variable from zero to $N$. Then
\[
                 \norm{F-A_N}_{C_a}
                   \le C_1 e^{c_0D}4^{-N}.
\]
Every retained Taylor coefficient agrees exactly, and coordinate
parities are preserved. For each fixed integer $m\ge1$ one can
choose $N=\lceil B_0(D+1)\rceil\ge 2m$ with $B_0$ fixed so that
the right side is at most $N^{-m}$.
\end{lemma}

\begin{proof}
Cauchy's formula applied on the product of boundary circles
bounds the coefficient at $\nu$ in Euclidean norm by
$C_0e^{c_0 D}(4a)^{-|\nu|}$. On $C_a$ sum the geometric series
over indices for which at least one coordinate exceeds $N$. The
sum is at most $d(4/3)^d4^{-N-1}$ times the prefactor. Truncation
deletes coefficients and leaves the others unchanged. For the
last assertion choose $B_0$ so large that $c_0D\le N\log(2)$
and $C_1 2^{-N}\le N^{-m}$ for all $N\ge B_0$.
\end{proof}

\subsection{Uniformity for varying certificates}

Suppose the polynomials
\[
                    P=\sum_j h_j\sum_\ell q_{j\ell}^2\in M_D
\]
are bounded on $\Phi(C_a)$ by a common constant $C$. We ignore
the generators vanishing identically on $L$ and terms equal to
zero. On the box $B$ just constructed one has
\[
                 \norm{q_j(z)}^2\le C/\min_B h_j .
\]
The important point is that the left hand side is the sum of the
squares. Bounding each square separately and adding the resulting
estimates would introduce the length of the given representation.

Choose $a$ sufficiently small at the outset that $\Phi$ and all
analytic prefactors are holomorphic on a neighborhood of the
closed polydisk of radius $4a$. The image of that polydisk is
bounded. Since the entries of $q_j$ have degree at most $D$ on
$L$, Lemma~\ref{lem:complex} gives precisely the hypothesis of
Lemma~\ref{lem:taylor} for each $F_j$. We can combine the finitely
many tuples into one orthogonal direct sum before truncating.
It follows that for fixed $m$ and $N=\lceil B_0(D+1)\rceil$ there
are polynomial tuples $A_j$ of coordinate degrees at most $N$
with
\begin{align}
 \left(\sum_j\norm{A_j(v)-F_j(v)}^2\right)^{1/2}
       &\le N^{-m} \quad(v\in C_a),\label{eq:trunc}\\
 [v^\nu]A_j&=[v^\nu]F_j\quad (|\nu|\le 2m).\notag
\end{align}
Brackets denote Taylor coefficients at zero. The stronger
coefficientwise truncation property will also be used below.

If $R$ is a polynomial of degree at most $D$ with
$\norm{R}_{\Phi(C_a)}\le\eta$, we can apply the same argument to
$R\circ\Phi$ divided by $\eta$ when $\eta>0$. Its truncation has
norm at most $2\eta$ on $C_a$ and retains the Taylor coefficients
through degree $2m$. If $\eta=0$ the restriction vanishes identically
since $B$ has interior in $L$. This separate use of the argument
for the error avoids any assumption on the error outside the
chosen neighborhood.

\section{A coefficient proof for the squarefree product}\label{sec:elementary}

We first prove the lower half of Theorem~\ref{thm:two} by a direct
estimate. It also proves the lower bound for any number of
constraints with all proper subproducts allowed. An argument with
initial forms in the next sections will dispense with the
squarefree hypothesis.

\subsection{An interior estimate}

We record a polynomial derivative bound, including a short proof
of the version with an absolute constant. Only its linear dependence
on degree per derivative matters for the rate.

\begin{lemma}\label{lem:bern}
For each multi-index $\nu$ and fixed $a>0$, a polynomial tuple
$A$ of coordinate degrees at most $N\ge1$ satisfies
\begin{equation}\label{eq:bern}
 \norm{[v^\nu] A}\le C_{\nu,a}N^{|\nu|}\norm{A}_{C_a}.
\end{equation}
In one dimension
$\sup_{|t|\le a/2}\norm{A'(t)}\le C_* N\norm A_{[-a,a]}/a$
for an absolute constant $C_*$.
\end{lemma}

\begin{proof}
For a scalar polynomial $q$ put
$T(\theta)=q(a\cos\theta)$ and $M=\sup_{[-a,a]}|q|$.
The function $T$ is a trigonometric polynomial with frequencies
between $-N$ and $N$. Multiplying its Laurent polynomial by $z^N$,
where $z=e^{i\theta}$, yields a polynomial bounded by $M$ on the
unit circle. The maximum principle on the disk gives
$|T(\theta)|\le M e^{N|\Im\theta|}$ for $\Im\theta\ge0$.
For the other half-plane use the reversed frequencies. Cauchy's
derivative estimate on the circle of radius $1/N$ about a real
$\theta$ gives $|T'(\theta)|\le eNM$. Dividing by $a|\sin\theta|$
proves the stated derivative estimate, with $C_*=4$, and more
generally a bound $C_\lambda NM/a$ on $[-\lambda a,\lambda a]$
for any fixed $\lambda<1$.

Apply the scalar argument to inner products with unit vectors and
take their supremum. This proves the vector bound. Differentiate
successively on $|\nu|$ nested cubes whose radii decrease in equal
steps from $a$ to $a/2$. Each derivative costs at most a fixed
constant times $N$. Evaluating at zero and dividing by $\nu!$
gives \eqref{eq:bern}, with the order-zero case immediate.
\end{proof}

\subsection{The missing coefficient}

In this section assume that $k=d\ge2$, that every $S_j$ in
\eqref{eq:unit} is proper, and set $P_0(u)=u_1\cdots u_k$.
Suppose there is a degree-$D$ representation of
$\prod_i g_i+\eps$, where $0<\eps\le1$. On the cube in the
chart \eqref{eq:chart} the identity reads
\begin{equation}\label{eq:corner}
               P_0(u)^2+\eps=\sum_j\norm{F_j(u)}^2.
\end{equation}
Write $e_0=\sqrt\eps$. Here it is convenient to choose the
Taylor truncation degree depending on the accuracy. The exponential
estimate of Lemma~\ref{lem:taylor} permits an integer $N\ge2$
such that
\[
 N\le C\big(D+1+\log(1/\eps)\big),\qquad
 \norm{A_j-F_j}_{C_a}\le e_0
\]
for every $j$. The preliminary uniform bound for
\eqref{eq:corner} is independent of $\eps$.

Two consequences are
\begin{align}
       \norm{A_j(u)}&\le |P_0(u)|+2e_0,\label{eq:point}\\
       [u^{2\one}]\sum_j\norm{A_j(u)}^2&=1.\label{eq:one}
\end{align}
Here $\one=(1,\ldots,1)$. The first line follows by taking
square roots in \eqref{eq:corner} and adding the truncation error.
For the second line, each coefficient used in computing the
coefficient at $2\one$ has every index at most two. These are all
retained even when $N<2k$. On real arguments the square of the
norm is an ordinary sum of polynomial squares, so we may multiply
the Taylor series directly.

Fix one $A=A_j$ and put $A_\nu=[u^\nu]A$. If $\nu_i=0$ for some
$i$, the coefficient may be computed on the face $u_i=0$. On that
face $\norm A\le2e_0$, hence
\begin{equation}\label{eq:face}
                \norm{A_\nu}\le C_\nu e_0 N^{|\nu|}.
\end{equation}
The other coefficients require a saving of $k$ powers of $N$
over the unweighted derivative estimate.

\subsection{Division after subtracting faces}

Let $E_i$ denote evaluation at $u_i=0$, regarded as producing a
polynomial independent of $u_i$. Define
\[
          \Delta_0 A=\prod_{i=1}^k(1-E_i)A,\qquad
          H=\frac{\Delta_0 A}{P_0}.
\]
The operators commute and delete exactly the monomials missing
some coordinate. Thus $H$ is a polynomial of coordinate degrees
at most $N-1$.

Choose $\delta=a/(8C_*N)$. On the part of $C_a$ where
$|u_i|\ge\delta$ for every $i$, expand the product of the
operators. The unevaluated term contributes at most
$|P_0|+2e_0$ and every other term at most $2e_0$. Dividing by
$|P_0|$ gives
\[
                  \norm H\le 1+2^{k+1}e_0\delta^{-k}.
\]
We explain why the thin central strips can be put back at a
constant cost.

For one coordinate, fix the others. Let $M$ be the maximum on
the full interval and $M_0$ the maximum outside $(-\delta,\delta)$.
If a maximum occurs inside this gap, compare its value to the
nearer endpoint of the gap. The segment lies in $[-a/2,a/2]$,
so Lemma~\ref{lem:bern} gives
\[
              M\le M_0+\delta C_*N M/a\le M_0+M/8.
\]
Otherwise $M=M_0$. Thus in either case $M\le2M_0$. Apply this
successively in the $k$ coordinates, keeping the as yet untreated
coordinates outside the gaps. We obtain
\[
                     \norm H_{C_a}\le C(1+e_0N^k).
\]
If $\nu_i\ge1$ for every $i$, then $A_\nu=[u^{\nu-\one}]H$.
Another application of Lemma~\ref{lem:bern} gives
\begin{equation}\label{eq:positive}
             \norm{A_\nu}\le C_\nu
                        N^{|\nu|-k}(1+e_0N^k).
\end{equation}

\subsection{Pairing the coefficients}

In \eqref{eq:one} we sum scalar products of coefficients with
$\nu+\mu=2\one$ within each tuple. If both indices are positive
in every coordinate they must be equal to $\one$. But
$A_{j,\one}=0$ since $S_j$ is proper and some variable has even
parity. This removes exactly the pair for which no small factor
is available.

If both indices miss a coordinate, \eqref{eq:face} bounds the
absolute value of the scalar product by $C e_0^2N^{2k}$. If
exactly one misses a coordinate, use \eqref{eq:face} for that
index and \eqref{eq:positive} for the other. The resulting bound
is $C e_0 N^k(1+e_0 N^k)$. There are at most $(s+1)3^k$ pairs.
It follows that
\[
                    1\le C(e_0N^k+e_0^2 N^{2k}).
\]
In particular $N\ge c\eps^{-1/(2k)}$. Since
$1+\log(1/\eps)=o(\eps^{-1/(2k)})$ as $\eps\downarrow0$, the
upper choice of $N$ forces $D\ge c'\eps^{-1/(2k)}$ for sufficiently
small $\eps$.

This proof covers all the generators of Theorem~\ref{thm:two}:
take $k=2$ and choose the two-dimensional slice described in
Section~\ref{sec:charts}. The inactive generators have empty
parity set. This completes the proof of Theorem~\ref{thm:two}.
It also proves that the unperturbed product is absent from the
module, since any representation at zero would work at every
positive margin by adding a constant square.

\section{Weighted Taylor estimates for certificate entries}\label{sec:jets}

The division argument detects a product in which each exponent is
one. For higher exponents, vanishing of a polynomial on a face
only bounds the coefficient of order zero in the corresponding
variable. We will need control of intermediate derivatives as well.
Here we use a polynomial localized near the origin, constructed
from the endpoint polynomials already used for the upper bound.

\subsection{A derivative estimate with a vanishing weight}

Let $|v|_\infty=\max_i|v_i|$ for $v\in\R^d$. We use this norm for
the argument and the Euclidean norm for the values of vector
functions.

\begin{lemma}\label{lem:localized}
Fix $a>0$, $m\ge1$ an integer and a dimension $d$. Let $A$ be a polynomial tuple of
coordinate degrees at most $N\ge1$ and suppose
\[
             \norm{A(v)}\le B\big(|v|_\infty^m+N^{-m}\big)
                      \quad(v\in C_a).
\]
For every fixed multi-index $\nu$ there is a constant independent
of $A,N,B$ and the number of components such that
\begin{equation}\label{eq:jbound}
                   \norm{[v^\nu]A}\le C_\nu B N^{|\nu|-m}.
\end{equation}
\end{lemma}

\begin{proof}
Use $b_N$ from Lemma~\ref{lem:power} and set
\[
                  W(v)=\prod_{i=1}^d b_N(v_i^2/a^2)^m.
\]
This is a polynomial of coordinate degrees at most $2m(N-1)$.
It equals one at zero, has modulus at most one on $C_a$, and
for $v\ne0$ satisfies
\[
                 |W(v)|\le
               \left(\frac{2a}{\sqrt3 N |v|_\infty}\right)^m.
\]
Indeed, use the decay estimate from the proof of
Lemma~\ref{lem:power} on a coordinate of maximum modulus, and
the bound one on the other coordinates. Hence
$\norm{WA}_{C_a}\le C B N^{-m}$. Applying
Lemma~\ref{lem:bern} to $WA$ and to $W$ gives
\[
 \norm{[v^\nu](WA)}\le C_\nu B N^{|\nu|-m},\qquad
       |[v^\nu]W|\le C_\nu N^{|\nu|}.
\]
The degrees in these applications are at most $(2m+1)N$ in each
variable. Finally use $W(0)=1$ and write
\[
 [v^\nu]A=[v^\nu](WA)-
       \sum_{0<|\mu|,\ \mu\le\nu}([v^\mu]W)([v^{\nu-\mu}]A),
\]
where $\mu\le\nu$ is coordinatewise. Induction on $|\nu|$ proves
\eqref{eq:jbound}.
\end{proof}

The power of $N$ in \eqref{eq:jbound} can be negative. In
particular the small derivatives of low order and the large
derivatives of high order are treated together. After replacing
$v$ by $v/N$ and multiplying the polynomial by $N^m$, every fixed
Taylor coefficient is bounded.

\begin{remark}
One might try to apply an ordinary derivative estimate directly
on $C_{1/N}$. This would charge a factor $N$ for the degree and
another factor $N$ for rescaling the interval. Localization by
$W$ lets us apply the derivative estimate on a fixed cube, paying
only the first factor.
\end{remark}

\subsection{A finite-dimensional estimate for the low degrees}

For a vector-valued analytic function $F$ at zero, let $F_{[j]}$
be its homogeneous Taylor term of degree $j$. We use $\norm F_*$ to
denote the maximum of the norms of the coefficients of a polynomial
of bounded degree. For fixed degree and source dimension, this norm
is equivalent to the uniform norm on $C_1$, with constants
independent of the target dimension. One inequality follows by
summing coefficients. The other follows from
Lemma~\ref{lem:bern} with the fixed degree.

For a rectangular matrix $V$ write $\norm V_F^2=\tr(V\T V)$.
The following lemma is stated for matrices because it costs no
extra argument. With one column it applies to sums of squares
of scalars.

\begin{lemma}\label{lem:smalljets}
Let $B_j(v)$ be real homogeneous matrix polynomials of degrees
$j=0,\ldots,2m$, with the same number of rows and $q$ columns.
Assume $\norm{B_j}_*\le C_0$ for every $j$, and set
\[
               H_l=\sum_{i+j=l} B_i\T B_j
                  \qquad(0\le l\le 2m).
\]
Suppose $\norm{H_l}_*\le C_0\delta$ for $0\le l<2m$, where
$0\le\delta\le1$. With constants depending only on $C_0,d,m,q$,
\begin{align}
    \norm{B_j}_*&\le C\delta^{1/2^{j+1}}
                           &&(0\le j<m),\label{eq:small}\\
    \norm{H_{2m}-B_m\T B_m}_*&\le C\delta^{1/2^m}.\notag
\end{align}
\end{lemma}

\begin{proof}
The trace of $H_0$ equals $\norm{B_0}_F^2$, giving the first
estimate for $j=0$. Suppose it holds for indices below $j<m$.
At each point of $C_1$,
\[
 \norm{B_j(v)}_F^2=\tr H_{2j}(v)-
            2\sum_{i=0}^{j-1}\tr\big(B_i(v)\T B_{2j-i}(v)\big).
\]
Use Cauchy--Schwarz for the entry inner product. Each product
in the sum has one factor bounded by $C\delta^{1/2^j}$ and the
other by a constant. The trace term is $O(\delta)$. Taking the
square root and passing from the uniform norm back to the
coefficient norm gives the claim. In degree $2m$ all terms
other than $B_m\T B_m$ contain one factor of degree less than $m$.
The Frobenius norm of $U\T V$ is at most $\norm U_F\norm V_F$.
This proves the last estimate, again uniformly in the number of
rows.
\end{proof}

The small exponent on $\delta$ is of little importance. What
matters is that a fixed distance from all admissible squares forces
$\delta$ to be bounded away from zero. The next section identifies
the admissible squares and proves that their cone is closed.

\section{A local obstruction from the initial form}\label{sec:local}

\subsection{The possible homogeneous squares}

Keep the variables $v=(u,y)$ of \eqref{eq:chart} and a collection
$\cA$ of subsets of $[k]$. A homogeneous row $b(v)$ of degree $m$
with $q$ entries has parity $S$ if
\[
        b(\eta_1u_1,\ldots,\eta_ku_k,y)
                       =\left(\prod_{i\in S}\eta_i\right)b(u,y)
             \quad(\eta_i\in\{-1,1\}).
\]
The $y$ variables have no imposed parity. Equivalently, in every
nonzero monomial the $u_i$ exponents are odd exactly on $S$.
Define the cone
\begin{equation}\label{eq:C}
 \cH_m(\cA,q)=\left\{\sum_{S\in\cA} B_S\T B_S:
             \text{all rows of }B_S
             \text{ have degree }m\text{ and parity }S\right\}
\end{equation}
in the space of symmetric $q$ by $q$ homogeneous matrix polynomials
of degree $2m$. The rows here are homogeneous and zero rows are
allowed. The list $\cA$ need not be closed under taking subsets.

\begin{lemma}\label{lem:closed}
The cone $\cH_m(\cA,q)$ is closed. There is a uniform bound on the
number of rows needed in each summand, depending only on
$d,m,q,\cA$.
\end{lemma}

\begin{proof}
For a fixed parity take as basis the admissible degree-$m$
monomials times the $q$ standard rows. Stack these basis rows in
a matrix $V_S$. Each summand can be written
$V_S\T G_S V_S$ for a positive semidefinite real matrix $G_S$.
Conversely a square root of $G_S$ produces the stated
representation, with at most one row per basis element. Omit any empty
spaces.

The matrix $A_S=\int_{C_1}V_S V_S\T\dd v$ is positive definite.
Indeed a nonzero linear combination of the basis rows cannot
vanish throughout an open cube. Thus for $G_S\succeq0$,
\[
      \int_{C_1}\tr(V_S\T G_S V_S)\dd v
              =\tr(G_S A_S)\ge \lambda_{\min}(A_S)\tr G_S.
\]
Along a convergent sequence in the cone, the integral of the
trace of the total polynomial stays bounded. Each integral above
is nonnegative. Consequently all the Gram matrices are bounded.
Pass to a common convergent subsequence. Its limits are positive
semidefinite and represent the limit polynomial.
\end{proof}

In a general linear image of a positive semidefinite cone,
closedness need not be automatic. Here the integral supplies a
strictly positive test on every nonzero positive Gram block.

\subsection{A local hypothesis on the generators}

We allow a mild extension of \eqref{eq:unit}. On the fixed affine
slice $L$, assume that every generator whose restriction is
nonzero has a representation near $p$ of the form
\begin{equation}\label{eq:analytic}
                 h_j=\sum_{\ell}g_{S_{j\ell}}\,a_{j\ell}^2,
                     \qquad S_{j\ell}\in\cA,
\end{equation}
with finitely many real analytic $a_{j\ell}$.
Include $h_0=1$ and $\varnothing\in\cA$. A strictly positive
analytic factor in \eqref{eq:unit} is covered by taking its square
root. In \eqref{eq:analytic} the individual coefficients may
vanish at $p$. After the substitution, each $h_j\circ\Phi$ is
nonnegative on $C_a$ for $a$ sufficiently small.

There is still a box $B\subset\Phi(C_a)$ of the required kind.
The open image of the part with $u_i>0$ has nonempty interior in
$L$. A nonzero polynomial on $L$ has a zero set with empty interior,
as does a finite union of such sets by taking the product. Thus
we can choose a point of the open image where all the nonzero
restricted generators are positive.

Let $M_D^{(q)}(h)$ denote the matrix version of the truncated
module:
\[
             P=\sum_{j=0}^s h_j Q_j\T Q_j,\qquad
                  \deg(h_j Q_j\T Q_j)\le D,
\]
where each $Q_j$ is a polynomial matrix with $q$ columns, with
arbitrarily many rows, and the degree is the maximum degree of an
entry. Its diagonal entries show that every entry of $Q_j$ has
degree at most $D$ whenever the weighted block is nonzero. For a
symmetric matrix polynomial $P$ put
$\norm P_E=\sup_{z\in E}\norm{P(z)}_F$. This reduces to the
previous convention when $q=1$.

\subsection{The local theorem}

\begin{theorem}\label{thm:local}
Assume the hypotheses of \eqref{eq:chart} and
\eqref{eq:analytic}, and fix a sufficiently small cube $C_a$.
Let $f$ be a fixed symmetric polynomial matrix with $q$ columns
such that
\begin{equation}\label{eq:lead}
                f\circ\Phi(v)=H(v)+O(|v|_\infty^{2m+1})
\end{equation}
for a homogeneous matrix $H$ of degree $2m\ge2$. Suppose
$H\notin\cH_m(\cA,q)$. There is $c>0$ such that for all $D\ge0$
and $P\in M_D^{(q)}(h)$,
\begin{equation}\label{eq:local}
                 \norm{P-f}_{\Phi(C_a)}\ge c(D+1)^{-2m}.
\end{equation}
\end{theorem}

\begin{proof}
Write $\eta=\norm{P-f}_{\Phi(C_a)}$. We may increase $D$ to
$\max\{D,\deg f\}$ since this changes $D+1$ by at most a fixed
factor. We may also assume $\eta\le1$.

\smallskip
\noindent\emph{The tuples on the slice.}
Fix any representation of $P$ and omit zero restricted weights.
On $B$,
\[
          h_j(z)\norm{Q_j(z)}_F^2\le\tr P(z)
             \le\sqrt q\big(1+\norm f_{\Phi(C_a)}\big).
\]
Each tuple is uniformly bounded there. By
\eqref{eq:analytic}, if we stack the matrices
\[
             F_{j\ell}(v)=u_{S_{j\ell}}a_{j\ell}(\Phi(v))
                                     Q_j(\Phi(v))
\]
into one matrix $F$, then $P\circ\Phi=F\T F$ on $C_a$.
Every row has a prescribed parity from $\cA$. Although the
total number of rows can vary, the number of analytic prefactors
is fixed. In particular the complex bound of Lemma~\ref{lem:complex}
and the truncation argument apply to this stack. The right side of
\eqref{eq:lead} gives
\begin{equation}\label{eq:Fbound}
          \norm{F(v)}_F^2=\tr P(\Phi(v))
                 \le C\big(|v|_\infty^{2m}+\eta\big).
\end{equation}

\smallskip
\noindent\emph{A common degree for the error and the squares.}
Take $N=\lceil B_0(D+1)\rceil$ as in \eqref{eq:trunc}, increasing
$B_0$ so that the same choice works for the error polynomial
$R=P-f$ as described at the end of Section~\ref{sec:charts}.
Let $A$ be the truncation of $F$. Its error is at most $N^{-m}$.
The truncation of $R\circ\Phi$ has norm at most $2\eta$. Both
truncations retain all terms through total degree $2m$.

Set $\delta=\eta N^{2m}$. If $\delta>1$, we already have the
conclusion, so assume $\delta\le1$. By \eqref{eq:Fbound},
\[
               \norm{A(v)}_F\le C(|v|_\infty^m+N^{-m}).
\]
Lemma~\ref{lem:localized} shows that
\begin{equation}\label{eq:scale}
              B_j=N^{m-j}F_{[j]}=N^{m-j}A_{[j]},
                    \quad 0\le j\le 2m,
\end{equation}
have uniformly bounded coefficient norms. Applying
Lemma~\ref{lem:bern} to the truncation of $R\circ\Phi$ instead
gives
\[
             \norm{(R\circ\Phi)_{[j]}}_*\le C\eta N^j
                         \quad(0\le j\le 2m).
\]
The use of two derivative estimates is deliberate. The entries
of $F$ have a vanishing envelope, whereas the error itself is
uniformly small.

\smallskip
\noindent\emph{Passage to the homogeneous cone.}
For $0\le l\le 2m$ we have the exact identity
\[
 \sum_{i+j=l}B_i\T B_j
       =N^{2m-l}\big((f\circ\Phi)_{[l]}+(R\circ\Phi)_{[l]}\big).
\]
The coefficient norm of the right side is bounded by $C\delta$
for $l<2m$. For $l=2m$ its distance from $H$ is at most $C\delta$.
Lemma~\ref{lem:smalljets} gives
\begin{equation}\label{eq:distance}
                \norm{H-B_m\T B_m}_*\le C'\delta^{1/2^m}.
\end{equation}
The homogeneous rows of $B_m$ retain the prescribed parities.
Hence $B_m\T B_m\in\cH_m(\cA,q)$. By
Lemma~\ref{lem:closed}, the distance of $H$ from this cone is
positive. Thus $\delta$ has a fixed positive lower bound.
Since $N\le (B_0+1)(D+1)$, this proves \eqref{eq:local}.
\end{proof}

\begin{remark}\label{rem:uniform}
The proof is uniform for families of objectives of bounded degree
with a common chart, a common bound in \eqref{eq:Fbound} and a
common positive lower bound on the initial-form distance. More
explicitly it is enough to bound the ratio
$\norm{f\circ\Phi(v)}_F/|v|_\infty^{2m}$ on the punctured cube.
This bounds $\norm f_{\Phi(C_a)}$ as well. All constants used
for the error depend on the chart and its inner box, independently
of $f$.
\end{remark}

Theorem~\ref{thm:local} gives a sufficient test for a quantitative
lower bound. A leading form lying in the cone gives no corresponding
local sufficiency assertion for an exact representation. For
example the leading square could vanish in some directions along
which a higher-order obstruction is visible on a smaller slice.

\section{The weighted nonface rule}\label{sec:weight}

\subsection{A monomial square on the coordinate planes}

If a sum of real squares is identically a monomial square, the
possible terms in the sum are strongly restricted. The simple
divisibility argument below is why a missing generator can have
effects far beyond its own degree.

\begin{lemma}\label{lem:mono}
Suppose $\lambda>0$, $\beta\in\N_0^d$, and finitely many
real polynomials $p_\ell(u)$ satisfy
\[
                       \sum_\ell p_\ell^2=\lambda u^{2\beta}.
\]
Then each $p_\ell$ is a constant multiple of $u^\beta$.
\end{lemma}

\begin{proof}
If $\beta_i>0$, setting $u_i=0$ makes every summand zero at all
real values of the remaining variables. Therefore each $p_\ell$
is divisible by $u_i$. Cancel $u_i^2$ and repeat for all the
powers of each variable. The sum of the remaining squares is a
constant. By the degree rule for sums of squares, the remaining
polynomials are constant.
\end{proof}

In particular, if $m=|\beta|$ and the odd support of $\beta$ is
absent from $\cA$, then $\lambda u^{2\beta}$ is outside
$\cH_m(\cA,1)$ in $d$ normal variables. The assumption that the
coefficient is positive matters only for the nontrivial membership
question. A negative coefficient would obstruct nonnegativity
itself.

\subsection{Moving to the appropriate stratum}

The least weight in \eqref{eq:w} arises at a point where only
the selected constraints are active. Looking solely at the original
intersection of all the hypersurfaces could give a smaller lower
bound. We give the argument for any fixed missing subset.

\begin{proposition}\label{prop:local-missing}
Suppose the local hypotheses of Theorem~\ref{thm:face} hold.
Fix $I\subseteq O_\alpha$ with $I\notin\Delta$ and put
$m_I=\sum_{i\in I}\alpha_i$. For every relative neighborhood $E$
of $p$ in $K(h_\Delta)$ there is a compact subset $E_I\subset E$
and a number $c_I>0$ such that
\[
         \norm{P-f_\alpha}_{E_I}\ge c_I(D+1)^{-2m_I}
                     \quad(P\in M_D(h_\Delta)).
\]
\end{proposition}

\begin{proof}
The original map $(g_1,\ldots,g_k)$ has a nonsingular minor at
$p$. Use its inverse on the corresponding $k$-plane, with the
other coordinates fixed. For sufficiently small positive $\tau$,
there is a point $p_I$ on this plane such that
\[
 g_i(p_I)=0\quad(i\in I),\qquad g_i(p_I)=\tau\quad(i\notin I).
\]
All the $b_j$ remain positive, and the chosen minor remains
nonsingular. If $I=[k]$ take $p_I=p$. Choose the point in an open
ambient neighborhood of $p$ whose intersection with $K(h_\Delta)$
is contained in $E$.

At $p_I$ the differentials of the $g_i$ for $i\in I$ are
independent. Choose a new slice of dimension $|I|$ and use only
these functions as normal coordinates. Shrink the chart so that
its real image $E_I$ of a closed cube lies in $E$ and all factors
outside $I$ stay strictly positive. Every generator $g_S$ on
this slice is the product of $g_{S\cap I}$ and a positive unit.
All auxiliary generators are themselves positive units. Thus the
allowed parities are contained in
\[
                       \cA_I=\{S\cap I:S\in\Delta\}.
\]
In particular $I\notin\cA_I$. Indeed $S\cap I=I$ would give
$I\subset S$ or $I=S$, implying $I\in\Delta$ by downward closure.

In the new chart the objective has initial term
\[
             \left(\prod_{i\notin I}g_i(p_I)^{\alpha_i}\right)
                             \prod_{i\in I} u_i^{2\alpha_i}.
\]
Its coefficient is positive and all $\alpha_i$ in the selected
set are odd. Lemma~\ref{lem:mono} excludes this term from the
cone in Theorem~\ref{thm:local}. The latter theorem proves the
estimate on $E_I$.
\end{proof}

\begin{proof}[Completion of Theorems~\ref{thm:face} and \ref{thm:approx}]
Take $I$ attaining the minimum in \eqref{eq:w}. Since $E_I\subset E$,
the proposition proves the lower bound in \eqref{eq:approx}.
If $P=f_\alpha+\eps$, the norm of the error is $\eps$ on $E_I$,
so $\eps\ge c_I(D+1)^{-2w}$. For small $\eps$ this gives
$D\ge c'\eps^{-1/(2w)}$. An exact certificate would violate the
same inequality at zero. The upper bounds and the face case were
proved in Section~\ref{sec:upper}.
\end{proof}

\subsection{Redundant constraints and local presentations}

The local and global requirements can be checked separately when
a list of generators is changed.

\begin{corollary}\label{cor:redundant}
Let $I$ attain \eqref{eq:w} for a nonface odd set. Suppose an
Archimedean module $M(h)$ contains all the face products $g_S$.
Assume that on a slice with coordinates $(g_i)_{i\in I}$ at a
point where $g_i=0$ for $i\in I$ and $g_i>0$ for $i\notin I$,
every nonzero restricted generator has a representation
\eqref{eq:analytic} involving only proper subsets of $I$.
Then $d_h(f_\alpha,\eps)=\Theta(\eps^{-1/(2w)})$.
\end{corollary}
\begin{proof}
Apply Proposition~\ref{prop:abstract} for the upper bound.
The initial form and its absent parity on the slice are the same
as in Proposition~\ref{prop:local-missing}, so
Theorem~\ref{thm:local} gives the lower bound.
\end{proof}

For example, with two transverse constraints $x,y$ one can add
$x+y$, $x^2+y^2$ and $xy(x+y)$ without affecting the exponent for
$xy$. For the last generator use
\[
                         xy(x+y)=x\,y^2+y\,x^2.
\]
These extra inequalities vanish at the corner. This illustrates
why a test based only on the gradients of the enlarged list of
constraints would be too restrictive. Adding $xy$ directly supplies
the missing parity and removes the divergence in degree.

A global version of this observation follows immediately. If two
finite lists generate the same quadratic module, their degree
functions agree up to an additive constant whenever finite. To see
this, replace each generator of one list by a fixed representation
using the other. The sum of squares multiplying that generator
costs no more than the original total degree. Applying the same
reasoning in reverse proves the assertion. Corollary~\ref{cor:redundant}
can also apply when equality of modules is unknown.

\section{Relaxation errors and local separating functionals}
\label{sec:dual}

At each large order there is a signed measure supported near the
intersection which passes all degree-restricted positivity tests and
integrates the product to a negative number of the sharp order.
The qualification that the measure is signed is indispensable.
A probability measure on the feasible set gives a nonnegative value.

\subsection{The two extremal values}

Let $\R[z]_{\le D}$ be the space of real polynomials of total
degree at most $D$. For $D\ge\deg f$ write
\begin{align*}
 \lambda_D(f)&=\sup\{\lambda:f-\lambda\in M_D(h)\},\\
 \mu_D(f)&=\inf\{\cL(f): \cL:\R[z]_{\le D}\to\R\ \text{linear},\\
          &\hspace{42mm}\cL(1)=1,\quad \cL(M_D(h))\ge0\}.
\end{align*}
The last inequality means nonnegativity on every element of the
cone. Equivalently,
\[
 \cL(h_j q^2)\ge0\quad
      \text{for every }q\text{ with }2\deg q+\deg h_j\le D
\]
for every nonzero $h_j$, including $h_0$. This equivalence follows
from the absence of cancellation of leading squares in a block.
In a monomial basis the inequalities say exactly that the moment
matrix and the indicated localizing matrices are positive
semidefinite at the available degrees.

For every such $\cL$ and admissible $\lambda$, $\cL(f)\ge\lambda$.
Evaluation at a point of $K(h)$ is feasible. When $f$ has minimum
zero there, we have
\begin{equation}\label{eq:weak}
                 \lambda_D(f)\le\mu_D(f)\le0.
\end{equation}
We will bound both quantities without any assumption of strict
feasibility or of attainment of the supremum.

\subsection{A finite-dimensional separation lemma}

\begin{lemma}\label{lem:separate}
Let $X$ be compact, $V\subset C(X,\R)$ a real vector space of
dimension $l<\infty$ containing $1$, and $C\subset V$ a convex
cone containing $1$ and $0$. Suppose
\[
       a=\inf_{P\in C}\norm{P-f}_X>0,\qquad
       f+b\in C\quad\text{for some }b>0,\quad f\in V.
\]
There is a signed atomic measure $\nu$ on $X$ with at most $l+1$
atoms such that
\[
 \nu(X)=1,\quad \norm{\nu}_{\mathrm{TV}}\le b/a,\quad
 \int_X P\dd\nu\ge0\ (P\in C),\quad
                   \int_X f\dd\nu\le-a.
\]
Total variation is the sum of the absolute masses after combining
coincident atoms.
\end{lemma}

\begin{proof}
Separate $C$ from the open ball of radius $a$ about $f$.
Finite-dimensional convex separation gives a nonzero linear
functional $\ell$ whose infimum on $C$ is at least its supremum
on this ball. Since $C$ is a cone containing zero, the infimum
must be zero. Normalize the dual norm of $\ell$ to one. Then
\[
            \ell(C)\ge0,\qquad
            \ell(f)+a\le0,\qquad 1\ge\ell(1)\ge a/b.
\]
The last lower bound follows by applying $\ell$ to $f+b$.

The dual unit ball of $V$ is the convex hull of the evaluations
$\pm\mathrm{ev}_x$ for $x\in X$. Indeed, the hull is compact by
finite dimensionality and compactness of $X$. If a point of the
dual ball lay outside it, separation would give a $v\in V$ at
which its value exceeded $\sup_X|v|$, an impossibility. By
Carath\'eodory's theorem $\ell$ is a convex combination of at
most $l+1$ such signed evaluations. Divide the corresponding
signed measure by $\ell(1)$. Since $0<\ell(1)\le1$, division
can only decrease the negative value of $\ell(f)$.
\end{proof}

For clarity, the finite-dimensional convex hull assertion used here
can be seen by reducing a convex combination until its selected
points are affinely independent. If they satisfy a nontrivial
affine relation, move the weights along it until one weight
vanishes. Thus $l+1$ points suffice. Compactness then follows by
parametrizing these combinations by a compact simplex and $l+1$
compact sets.

\subsection{Sharp signed witnesses on a slice}

\begin{theorem}\label{thm:atomic}
Assume Theorem~\ref{thm:face} with $O_\alpha$ a nonface, and let
$I$ attain \eqref{eq:w}. In any relative neighborhood of
$p$ there is a compact set $X$ on an affine $|I|$-plane such
that for all sufficiently large $D$ there are signed atomic
measures $\nu_D$ supported on $X$, of mass one, satisfying
\begin{align}
  \#\supp\nu_D &\le 1+\binom{D+|I|}{|I|},&
  \norm{\nu_D}_{\mathrm{TV}}&\le C,\label{eq:atoms}\\
 \int P\dd\nu_D&\ge0 \quad(P\in M_D(h_\Delta)),&
 \int f_\alpha\dd\nu_D&\le-cD^{-2w}.\notag
\end{align}
Moreover there are constants $c,C>0$ such that
\[
       -CD^{-2w}\le\lambda_D(f_\alpha)
          \le\mu_D(f_\alpha)\le-cD^{-2w}
\]
for all sufficiently large $D$.
\end{theorem}

\begin{proof}
Take $X=E_I$ as in Proposition~\ref{prop:local-missing}.
Use the space of restrictions to $X$ of polynomials of degree at
most $D$. Its dimension is at most the number of monomials on
the chosen plane. Restrict the cone as well. The distance in
Lemma~\ref{lem:separate} is at least $cD^{-2w}$ for large $D$.
By Proposition~\ref{prop:abstract} we can take $b=CD^{-2w}$ in
that lemma, after increasing $C$ to account for integer rounding.
This proves \eqref{eq:atoms}. Integration on the slice defines a
functional on all ambient polynomials of degree at most $D$.
It is feasible for $\mu_D$ by construction. The upper certificate
gives the lower bound on $\lambda_D$. Apply \eqref{eq:weak}.
\end{proof}

At the usual relaxation order $r$ the degree budget is $2r$.
Consequently the two errors have order $r^{-2w}$ in that convention
as well. In the original two-constraint problem the number of atoms
in \eqref{eq:atoms} is at most $1+(D+1)(D+2)/2$, independently of
the ambient dimension. The theorem does not require a description
of all optimal moment functionals.

There are two cautions concerning this localization. First, all
constants in \eqref{eq:atoms} are obtained after choosing the
neighborhood. As it shrinks, a uniform bound on total variation
is not asserted. Second, restriction to the slice takes place
after imposing the ambient degree constraint. No extension of a
certificate from the slice to the ambient module is required.

\section{Examples and the role of the presentation}
\label{sec:examples}

\subsection{Five transverse problems}

We spell out the consequences for Problems~4--8 of
\cite[Section 3.2]{BK}. We use $r$ for relaxation order. In each
case the minimum is zero. For the given presentation the lower
relaxation value lies between $-C r^{-4}$ and $-c r^{-4}$ for
large $r$, for positive constants. We verify the geometric and
algebraic hypotheses separately, since replacing the inequalities
by another presentation of the same domain could change this
assertion.

\paragraph{A quarter disk.}
The two coordinates and $1-x^2-y^2$ describe the feasible set of
Problem~4, with objective $xy$. The gradients of $x,y$ at zero
are the coordinate vectors, and the disk polynomial has value one.
It is also the Archimedean witness. Equation~\eqref{eq:disk}
is the corresponding certificate.

\paragraph{The square with linear generators.}
For Problem~5 take $1-x,1-y,1+x,1+y$ and the objective
$(1-x)(1-y)$. At $(1,1)$ the last two generators have value
two and the first two have independent gradients. The identity
\[
 2(1-x^2)=(1-x)(1+x)^2+(1+x)(1-x)^2
\]
and its counterpart for $y$ give the Archimedean witness
$2-x^2-y^2$ after rescaling and adding.

\paragraph{The square with quadratic generators.}
For Problem~6 take $1-x^2,1-y^2$ and their product. Their sum is
the same Archimedean witness. At $(1,1)$ the two gradients are
$(-2,0)$ and $(0,-2)$. Here the order agrees with
\cite[Theorem 2.12]{BGH}. A rate comparison does not determine
the exact formula for individual relaxation orders proposed in
\cite{BK}.

\paragraph{Two balls.}
For Problems~7 and 8 write $z=(x,y)\in\R\times\R^{n-1}$ with
$n=2$ or $3$, and set
\[
         g_\pm=1-(x\pm1/2)^2-\norm y^2 .
\]
Their sum is $3/2-2\norm z^2$. At $x=0$ and
$\norm y=\sqrt3/2$ the gradients are $(\mp1,-2y)$, which are
independent. The same calculation works for any $n\ge2$.
In dimension two the local estimate includes the lens studied in
\cite{Goel}. Restricting to the plane of the centers and one
transverse radius is sufficient in higher dimensions.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.14]
\begin{scope}[xshift=-2.7cm]
\fill[sea!12] (0,0)--(1.8,0) arc (0:90:1.8)--cycle;
\draw[ink,thick] (0,0)--(1.8,0) arc (0:90:1.8)--cycle;
\draw[sea,very thick] (0,.5)--(.5,.5)--(.5,0);
\fill[rust] (0,0) circle (2.3pt);
\node[below left] at (0,0) {$p$};
\node[below] at (1.1,0) {$x$};
\node[left] at (0,1.15) {$y$};
\end{scope}
\begin{scope}[xshift=2.2cm,yshift=.8cm]
\begin{scope}
\clip (-.65,0) circle (1.3);
\fill[sea!12] (.65,0) circle (1.3);
\end{scope}
\draw[ink,thick] (-.65,0) circle (1.3);
\draw[ink,thick] (.65,0) circle (1.3);
\draw[sea,thick,->] (0,1.126)--(-.48,.295);
\draw[sea,thick,->] (0,1.126)--(.48,.295);
\fill[rust] (0,1.126) circle (2.3pt);
\node[above] at (0,1.17) {$p$};
\end{scope}
\end{tikzpicture}
\caption{A quarter disk and a lens. The local argument uses a
small feasible box in normal coordinates. At the lens the arrows
indicate the independent inward normals.}
\end{figure}

\subsection{A simplex and a curved family}

On the standard simplex $x_i\ge0$, $\sum_i x_i\le1$ in $\R^k$,
the constraints $x_i$ give the active coordinates at the origin.
The remaining generator has value one there. To see that the
quadratic module is Archimedean, represent $1-x_i$ by adding
all the other coordinates to the slack. Formula \eqref{eq:interval}
then represents $x_i(1-x_i)$, and adding $1-x_i$ gives
$1-x_i^2$. Summing gives the required witness. Theorem~\ref{thm:face}
therefore applies to every system of additional squarefree
coordinate products on the simplex.

For a class of curved examples, let $p_i$ be arbitrary polynomials
on $\R^k$ with $p_i(0)=0$ and $\nabla p_i(0)=0$. Put
\[
      g_i(x)=x_i+p_i(x),\qquad b(x)=R^2-\norm x^2,\quad R>0.
\]
Add any specified collection of face products. The Jacobian of
the active coordinates at zero is the identity and $b$ is a
strictly positive Archimedean witness there. Thus the rate in
Theorem~\ref{thm:face} holds for every $R>0$, regardless of whether
there are other points at which the Jacobian loses rank. No
rational inverse for $(g_i)_i$ is needed. For example one may take
$g_1=x_1+x_2^3$ and $g_2=x_2+x_1^5$. The real inverse in a
neighborhood of the origin is all that the geometry requires,
and polynomiality gives its holomorphic extension there.

\subsection{Selecting additional products by their effect on degree}

Take four active constraints and
$\alpha=(1,3,5,7)$. The following table gives the weight in
\eqref{eq:w} for several presentations. A set of forbidden
subsets specifies the complex by listing its minimal nonfaces.

\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Minimal nonfaces & $w$ & degree exponent\\
\midrule
All pairs & $4$ & $1/8$\\
All triples & $9$ & $1/18$\\
$\{1,4\},\ \{2,3\}$ & $8$ & $1/16$\\
$\{1,3,4\},\ \{2,3,4\}$ & $13$ & $1/26$\\
$\{1,2,3,4\}$ & $16$ & $1/32$\\
\bottomrule
\end{tabular}
\end{center}

For instance in the third row the two sums are $1+7$ and
$3+5$. Adding only one of the two missing pairs cannot change
the order, since the other still supplies an obstruction of
weight eight. The second and fourth rows show that the smallest
cardinality of a nonface alone need not determine the answer.

One can also prescribe a target rate simultaneously for a family
of objectives. The following statement gives the unique least
complex under inclusion with this property.

\begin{proposition}\label{prop:design}
Fix a finite set $A$ of exponent vectors and a real number $r>0$.
Assume the local hypotheses of Theorem~\ref{thm:face} and that
the singleton presentation, including the $b_j$, is Archimedean.
The least simplicial complex containing all singletons for which
\[
       d_{h_\Delta}(f_\alpha,\eps)
                   =O_\alpha(\eps^{-1/(2r)})\quad(\alpha\in A)
\]
is generated by the singletons and all sets $I$ satisfying
\[
       I\subseteq O_\alpha,\qquad
           \sum_{i\in I}\alpha_i<r
           \quad\text{for some }\alpha\in A.
\]
\end{proposition}

\begin{proof}
If such a set is missing, the lower bound from that set alone has
exponent strictly larger than $1/(2r)$. Conversely, if all those
sets are included, every remaining nonface in an odd support has
weight at least $r$. Apply the upper part of Theorem~\ref{thm:face}
to each objective. Taking the downward closure adds no unnecessary
subsets, since each admissible weight is positive.
\end{proof}

\section{Changes of the objective}\label{sec:perturb}

A product is seldom the only term of an objective. The upper
estimate is stable under adding elements with fixed certificates.
The lower estimate is sensitive to which Taylor terms such an
addition introduces. We give criteria covering both stability and
failure of stability.

\subsection{A positive multiplier on the detecting slice}

\begin{theorem}\label{thm:variations}
Assume Theorem~\ref{thm:face} with $O_\alpha$ a nonface. Choose
a minimizing $I$ and a point $p_I$ as in
Proposition~\ref{prop:local-missing}. Write $\Phi_I$ for the chart
on its $|I|$-dimensional slice. Let
\[
                 f=\sigma f_\alpha+R
\]
where $\sigma$ is a sum of squares with $\sigma(p_I)>0$.
Suppose $R\in M(h_\Delta)$ and $R\circ\Phi_I$ vanishes to order
strictly greater than $2w$. Then the degree for $f+\eps$ has
order $\eps^{-1/(2w)}$. The corresponding uniform approximation
error on any compact feasible set containing the image of a small
cube in this chart has order $D^{-2w}$.
\end{theorem}

\begin{proof}
The representation of $R$ costs a fixed degree. For the other
term use Corollary~\ref{cor:sosweight}, including its proof of the
constant error estimate. On the slice the degree-$2w$ part of
$f\circ\Phi_I$ is the monomial square from
Proposition~\ref{prop:local-missing} multiplied by $\sigma(p_I)$.
All lower terms vanish. Lemma~\ref{lem:mono} and
Theorem~\ref{thm:local} prove the lower estimate in the uniform
norm. The degree conclusion follows as before.
\end{proof}

The same proof works for a sum of terms each having the upper
rate, provided their combined leading form on one chart is outside
the cone. It can be important to examine the combined form.
For instance, take the positive quadrant near zero and consider
\[
                      xy+\tfrac12 x^2+\tfrac12 y^2.
\]
The first term has a missing parity. The sum is
$\tfrac12(x+y)^2$, so it has a degree-two representation. The
additional terms have precisely the order that the strict
inequality in Theorem~\ref{thm:variations} excludes.

\subsection{A complete test for nonnegative quadratic forms on a corner}

A useful case of this observation involves a symmetric $k$ by $k$
matrix $A$ and the function
\[
                      f_A(z)=g(z)\T A g(z)
\]
where $g=(g_1,\ldots,g_k)\T$. Suppose $A$ is copositive, meaning
$x\T A x\ge0$ whenever all coordinates of $x$ are nonnegative.
Then $f_A\ge0$ on the feasible set. Let the complex $\Delta$ be
as in Theorem~\ref{thm:face} and set
\[
             E_\Delta=\{\{i,j\}: i<j,\ \{i,j\}\in\Delta\}.
\]
Consider the condition
\begin{equation}\label{eq:graphcone}
       x\T A x=x\T Bx+\sum_{\{i,j\}\in E_\Delta} c_{ij}x_ix_j,
                \qquad B\succeq0,\quad c_{ij}\ge0.
\end{equation}

\begin{proposition}\label{prop:graphcone}
Under the local hypotheses of Theorem~\ref{thm:face},
$f_A\in M(h_\Delta)$ if and only if \eqref{eq:graphcone} holds.
If it fails then $d_{h_\Delta}(f_A,\eps)\ge c\eps^{-1/4}$
for small $\eps$. If, in addition, $M(h_\Delta)$ is Archimedean
and \eqref{eq:graphcone} holds with the complete graph in place
of $E_\Delta$, the lower bound in the failure case is sharp.
\end{proposition}

\begin{proof}
An identity \eqref{eq:graphcone} gives a certificate by direct
substitution, using a Gram factorization of $B$. For the converse
use the full $k$-dimensional slice at $p$. The form in normal
square roots is
\[
                        H(u)=(u^2)\T A u^2
\]
where $u^2=(u_1^2,\ldots,u_k^2)\T$. It belongs to
$\cH_2(\Delta,1)$ precisely when it is a sum of squares of
linear combinations of the $u_i^2$, together with nonnegative
multiples of $u_i^2u_j^2$ on allowed edges. Indeed, a homogeneous
quadratic with fixed normal parity has either the empty parity or
the parity of a single pair. The first class consists of the
indicated linear combinations. The second consists of multiples
of $u_i u_j$. Since distinct monomials in $x$ remain distinct
under $x_i=u_i^2$, the resulting description is equivalent to
\eqref{eq:graphcone}.

If \eqref{eq:graphcone} fails, Theorem~\ref{thm:local} therefore
gives the lower bound and excludes membership. A representation
using all edges expresses $f_A$ as an ordinary sum of squares plus
a finite nonnegative linear combination of products $g_i g_j$.
Section~\ref{sec:binary} supplies the upper estimate for each
of these products.
\end{proof}

This proposition characterizes exact membership for every
copositive $A$. Its assertion about the sharp rate includes the
additional complete-graph condition. Nothing in the proof assumes
a decomposition involving all edges for every copositive matrix.

\begin{example}[A threshold in the coefficients]\label{ex:threshold}
Take $k=2$, only singleton faces, and
\[
          f=a g_1^2+2b g_1g_2+c g_2^2,\qquad
                 a,c\ge0,\quad b\ge-\sqrt{ac}.
\]
This is nonnegative on the feasible set, by completing the square
$\big(\sqrt a\,g_1-\sqrt c\,g_2\big)^2$ and adding
$2(b+\sqrt{ac})g_1g_2$. The matrix is positive semidefinite
exactly for $|b|\le\sqrt{ac}$. Thus for $b\le\sqrt{ac}$ the
objective has a fixed certificate. For $b>\sqrt{ac}$ its degree
has order $\eps^{-1/4}$ in the Archimedean case. Adding the pair
as a face gives a fixed certificate throughout the full range of
$b$.
\end{example}

\subsection{A family with a varying linear perturbation}

The local constants are sensitive to lower Taylor terms. For
example, adding a small positive multiple of $g_1+g_2$ removes
the order-four initial form after the square substitution. We give
a quantitative estimate valid when this perturbation and the
constant error tend to zero together.

\begin{proposition}\label{prop:variable}
Under the local hypotheses of Theorem~\ref{thm:two} write
$x=h_1$, $y=h_2$. There is $c>0$ such that for $0\le t,\eps\le1$,
\begin{equation}\label{eq:jointpert}
  xy+t(x+y)+\eps\in M_D(h)
       \quad\Longrightarrow\quad
          t(D+1)^2+\eps(D+1)^4\ge c.
\end{equation}
\end{proposition}

\begin{proof}
Use the two normal coordinates at $p$. The represented polynomial
becomes $u_1^2u_2^2+t(u_1^2+u_2^2)+\eps$. This family has a common
upper bound on the cube of Section~\ref{sec:charts}. Choose a
common truncation rule $N=\lceil B_0(D+1)\rceil$ for $m=2$.
Write $\delta=tN^2+\eps N^4$, and assume $\delta\le1$, as the
other case gives the desired estimate.

The norm of the stacked square roots is bounded by
\[
           |u|_\infty^2+\sqrt{2t}|u|_\infty+\sqrt\eps
                    \le C(|u|_\infty^2+N^{-2}).
\]
We used $t\le N^{-2}$ and $\eps\le N^{-4}$. Taylor truncation to
error $N^{-2}$ preserves this bound up to a constant. Hence
Lemma~\ref{lem:localized} gives bounded scaled coefficients
\eqref{eq:scale}. For the scaled square sum the constant is
$\eps N^4$, the quadratic term is $tN^2(u_1^2+u_2^2)$ and the
quartic term is $u_1^2u_2^2$. Lemma~\ref{lem:smalljets} puts
the latter within $C\delta^{1/4}$ of the allowed cone.
Lemmas~\ref{lem:mono} and \ref{lem:closed} give a positive distance,
so $\delta\ge c'$. Replacing $N$ by its upper bound proves
\eqref{eq:jointpert}.
\end{proof}

We next prove the matching exact degree estimate for the linear
perturbation. This requires a construction in which an error
proportional to $x+y$ is allowed to vanish at the corner.

\begin{proposition}\label{prop:perturbupper}
If $M(h)$ is Archimedean and $x=h_1$, $y=h_2$, then
\[
            xy+t(x+y)\in M_{\lceil C t^{-1/2}\rceil}(h)
                    \qquad (0<t\le1).
\]
\end{proposition}
\begin{proof}
Normalize $X=x/L$ and $Y=y/L$ by a common $L>0$ so that both
have interval certificates. Use the notation of \eqref{eq:binaryexp}
for $X,Y$ and put $\rho=(4N^2)^{-1}$. On the interval
$0\le R_N(s)\le\min\{s,\rho\}$, and hence
$\rho s-R_N(s)^2\ge0$. The identity
\begin{align*}
  R_1 R_2+\tfrac{\rho}{2}(X+Y)
     &=\tfrac12(R_1+R_2)^2\\
     &\quad+\tfrac12(\rho X-R_1^2)+\tfrac12(\rho Y-R_2^2)
\end{align*}
and Lemma~\ref{lem:univariate} give a representation at degree
$O(N)$. The other three terms in \eqref{eq:binaryexp} were
represented exactly. Multiply by $L^2$ and choose the least
$N\ge1$ with $L/(8N^2)\le t$. The difference in the coefficients
is nonnegative and $x+y\in M(h)$.
\end{proof}

Together these statements determine the joint dependence on
the two errors. If the local and global hypotheses both hold and
$t+\eps>0$, then, as $(t,\eps)\to(0,0)$ in the nonnegative quadrant,
\begin{equation}\label{eq:twoparam}
 d_h\big(xy+t(x+y),\eps\big)
       =\Theta\left(\min\{t^{-1/2},\eps^{-1/4}\}\right),
\end{equation}
where zero to a negative power is interpreted as infinity. Indeed,
at least one summand in \eqref{eq:jointpert} must be bounded below
by $c/2$. For the upper bound use whichever of the two representations
has smaller degree and add the unused perturbation. In particular
a vanishing linear term can lead to a family of exact certificates
whose degrees diverge even at zero constant margin.

\section{Perturbations by higher powers}\label{sec:powers}

We now take all proper products as generators and omit the
product of the full set. Here all the normal coordinates enter the obstruction.
We keep track of how much error can be absorbed by powers of the
individual constraints. This requires a refinement of the
correction estimate from Section~\ref{sec:upper}.

Let $k\ge2$ and suppose $\Delta$ consists of all proper subsets
of $[k]$. Assume the hypotheses of Theorem~\ref{thm:face}.
Let $a_i$ be positive odd integers, $w=\sum_i a_i$, and choose
an integer $r$ satisfying
\[
                 1\le r<w,\qquad r\le 2\min_i a_i.
\]
Write $f=g_1^{a_1}\cdots g_k^{a_k}$ and $U=\sum_i g_i^r$.
Every summand of $U$ has a fixed certificate, since an even
power is a square and an odd power uses a singleton.

\begin{theorem}\label{thm:two-parameters}
As $t,\eps\ge0$ tend to zero with $t+\eps>0$, one has
\[
             d_{h_\Delta}(f+tU,\eps)=
             \Theta\left(\min\left\{
                  t^{-1/(2(w-r))},\eps^{-1/(2w)}
                                      \right\}\right).
\]
\end{theorem}

\subsection{The local scale}

In the chart at the common zero the objective with margin becomes
\[
              \prod_i u_i^{2a_i}+t\sum_i u_i^{2r}+\eps .
\]
Repeat the proof of Proposition~\ref{prop:variable} with $m=w$
and $\delta=t N^{2(w-r)}+\eps N^{2w}$. When $\delta\le1$ we have
\[
 \sqrt t\,|u|_\infty^r\le N^{-(w-r)}|u|_\infty^r
                \le |u|_\infty^w+N^{-w}.
\]
For the last step separate $|u|_\infty\le N^{-1}$ from the
complement. Thus the full stack of square roots after truncation
satisfies Lemma~\ref{lem:localized} with $m=w$. Its scaled
square sum has coefficient norm at most $C\delta$ in every
degree below $2w$. Its degree-$2w$ term is the unchanged monomial
square, which has positive distance from the cone by
Lemmas~\ref{lem:mono} and \ref{lem:closed}. By
Lemma~\ref{lem:smalljets} this forces
\[
                 t(D+1)^{2(w-r)}+\eps(D+1)^{2w}\ge c.
\]
This proves the claimed lower bound for the degree.

\subsection{Covering the term with every residual factor}

For the upper proof choose a common $L>0$ with
$X_i=g_i/L$ in the certified unit interval. For the moment use the
normalized variables. Expand $\prod X_i^{a_i}$ by
\eqref{eq:powersplit}. Among the terms with no corrections, every
one except $\prod_i V_i$ has an exact module certificate of degree
$O(N)$, since all proper subsets are faces. Set
\[
                  W_i=N^{2a_i}V_i.
\]
For $0\le x\le1$ the corresponding univariate polynomial satisfies
\begin{equation}\label{eq:W}
          0\le W_i(x)\le C_i,\qquad
          W_i(x)^2\le C'_i N^{2r}x^r .
\end{equation}
The first bound is \eqref{eq:powerest}. For the second use
$V_{a_i,N}(x)\le x^{a_i}$ when $x\le N^{-2}$. Then
$(N^2 x)^{2a_i}\le(N^2 x)^r$ by the hypothesis $r\le2a_i$.
When $x\ge N^{-2}$ use the first bound. Both squared inequalities
have interval certificates of degree $O(N)$.

Let $A=W_1$ and $B=\prod_{i=2}^k W_i$. We have
\[
 C N^{2r}X_1^r-A^2\in M_{O(N)},\qquad
 C N^{2r}X_2^r-B^2\in M_{O(N)}
\]
for a sufficiently large common $C$. Here and below $M_{O(N)}$
denotes membership with some degree budget bounded by a fixed
constant times $N$. For the second estimate put
$Z=\prod_{i=3}^k W_i$ and $C_Z=\prod_{i=3}^k C_i$, both taken
to be one for $k=2$. Then
\begin{align*}
 C_Z^2 C'_2 N^{2r}X_2^r-B^2
  &= C_Z^2(C'_2 N^{2r}X_2^r-W_2^2)\\
  &\quad+W_2^2(C_Z^2-Z^2).
\end{align*}
Use Lemma~\ref{lem:prod} for the last factor. Increasing the
constant is legitimate since each $X_i^r$ has a fixed certificate.
Adding the two bounds and $(A+B)^2$ gives
\begin{equation}\label{eq:allres}
      \prod_i V_i+\tfrac C2 N^{-2(w-r)}(X_1^r+X_2^r)
                      \in M_{O(N)}.
\end{equation}
This avoids multiplying a module element by a weight whose
positivity is certified only on the interval.

\subsection{Paying for a correction without a constant}

There is one extra issue at zero constant margin. The exponentially
small errors in Section~\ref{sec:upper} were covered by constants.
We now need to absorb them by polynomials vanishing at the
corner.

For a term $T$ containing a correction choose one such index $j$.
Put $l=2\lceil r/2\rceil$, so $l$ is even, $r\le l\le r+1$,
and $l\le 8a_jN$. Factor $T=X_j^l T'$ using
\[
                      E_{a_j,N}(X_j)=
                    X_j^l\,2^{-8a_jN} X_j^{8a_jN-l}.
\]
The product of the individual interval bounds for $T'$ is at most
$C 2^{-8N}$. The original sign is included in $T'$. Formula
\eqref{eq:box} yields $T'+C2^{-8N}\in M_{O(N)}$. Multiply by
the square $X_j^l$ and use the fixed interval certificate for
$X_j^r-X_j^l$ to conclude that
\[
                          T+C2^{-8N}X_j^r\in M_{O(N)}.
\]
After summation the exponential corrections are bounded in
coefficient by a constant times $N^{-2(w-r)}$. Add nonnegative
multiples of $X_i^r$ as needed to equalize coefficients. Together
with \eqref{eq:allres} this gives
\[
             \prod_i X_i^{a_i}+C_*N^{-2(w-r)}\sum_i X_i^r
                                   \in M_{O(N)} .
\]
Multiplication by $L^w$ replaces $C_*$ by $C_* L^{w-r}$. Choosing
$N$ large enough to make the coefficient at most $t$ and adding
the surplus gives the first upper bound when $t>0$. For $\eps>0$
the other upper bound follows from Theorem~\ref{thm:face} by
adding $tU$. This completes the proof of
Theorem~\ref{thm:two-parameters}.

\begin{example}
For three transverse constraints with all pair products available,
the degree for $g_1g_2g_3+\eps$ has order $\eps^{-1/6}$. Replacing
the constant by $t(g_1+g_2+g_3)$ gives exact degree of order
$t^{-1/4}$. Replacing it by $t(g_1^2+g_2^2+g_3^2)$ gives order
$t^{-1/2}$. In the last two statements the degree is the least
one for an exact certificate at positive $t$. Both perturbations
vanish at the common zero.
\end{example}

\section{Interior zeros and radial denominators}\label{sec:radial}

There is a second application of the initial-form estimate, in
which all the generators are strictly positive at the point of
interest. The parity restriction disappears. An obstruction can
nonetheless remain because a nonnegative homogeneous polynomial
need not be a sum of squares. We treat matrix-valued objectives as
well. For them the obstruction can already occur in degree two.

Write $H(z)$ for a symmetric $q$ by $q$ homogeneous polynomial
matrix of degree $2m\ge2$. Put
\[
                    s=z_1^2+\cdots+z_n^2.
\]
We call $H$ a matrix sum of squares if $H=B\T B$ for a polynomial
matrix $B$. In this definition for a homogeneous $H$ we may always
take the rows of $B$ to be homogeneous of degree $m$. Indeed
the trace is an ordinary sum of squares. If there are nonzero
entries of $B$, both the lowest and the highest homogeneous terms
of the trace have degrees twice the corresponding extremal degrees
among the entries. Thus these extremal degrees both equal $m$.

For a finite list $h$ denote by $d_h^{(q)}(H,\eps)$ the least
degree of a representation of $H+\eps I_q$ in the matrix module.
A scalar certificate times $I_q$ is a matrix certificate, by
repeating each square in each column using separate rows.

\begin{theorem}\label{thm:radial}
Suppose $M(h)$ is Archimedean and $h_j(0)>0$ for every generator.
Suppose $s^l H$ is a matrix sum of squares for some integer
$l\ge0$. Either $H$ is itself a matrix sum of squares or
\[
             d_h^{(q)}(H,\eps)=\Theta(\eps^{-1/(2m)}).
\]
In the latter case the uniform distance to $M_D^{(q)}(h)$ on
any compact subset of $K(h)$ containing a neighborhood of zero
has order $D^{-2m}$.
\end{theorem}

The lower bound is Theorem~\ref{thm:local} with no normal variables,
using the identity chart and $\cA=\{\varnothing\}$. With no parity
restriction the cone in \eqref{eq:C} is exactly the cone of
homogeneous matrix sums of squares. The Frobenius norm of $\eps I_q$
is $\sqrt q\,\eps$, which changes only the constant. The upper
bound requires a way to remove a fixed power of $s$ from a
representation.

\subsection{Domination in both signs}

\begin{lemma}\label{lem:gram}
For every $H$ as above and every $L>0$ there is $A>0$ such that
\[
                  A(s/L)^m I_q\ \pm H
\]
are both matrix sums of squares.
\end{lemma}
\begin{proof}
Let $V$ consist of all rows $z^\beta e_i\T$ with $|\beta|=m$
and $1\le i\le q$, where $e_i$ are the standard column vectors.
Every monomial of total degree $2m$ is a product of two monomials
of degree $m$, by distributing its individual factors into equal
groups. Hence there is a symmetric real matrix $G$ with
$H=V\T G V$. To obtain a symmetric matrix, one may first represent
each entry separately and then average the coefficient matrix
with its transpose.

The multinomial expansion of $(s/L)^m I_q$ gives a positive
definite diagonal coefficient matrix $G_0$ in this representation.
The entries are $L^{-m}m!/\beta!$, repeated in each column.
Choose $A$ large enough that $AG_0\pm G\succeq0$. Factoring the
two matrices gives the desired representations.
\end{proof}

\subsection{Removing the denominator}

Choose $L>0$ such that $t=s/L$ satisfies \eqref{eq:normalize}.
Such a choice exists since $s$ is a sum of squares and the
Archimedean witness bounds $s$. Enlarge the exponent $l$, if
needed, to a positive even integer $b\ge l$. Since powers of $s$
are sums of squares, $t^b H$ is still a matrix sum of squares.

With $b_N$ as in Section~\ref{sec:upper}, set
\[
                        a_N(x)=b_N(x)^m.
\]
It is a polynomial of degree at most $m(N-1)$ with $a_N(0)=1$.
On the unit interval it satisfies
\begin{equation}\label{eq:radialcut}
               |a_N|\le1,\qquad x^m a_N(x)^2
                                     \le (4/3)^m N^{-2m}.
\end{equation}
Since $1-a_N(x)^2$ vanishes at zero, we have the identity
\begin{equation}\label{eq:multiple}
 (1-a_N(t)^2)^b H
       =\left(\frac{1-a_N(t)^2}{t}\right)^b(t^b H).
\end{equation}
The quotient denotes evaluation of a polynomial quotient formed
in the univariate ring before substitution. It is defined also
at the origin. The even power makes the first factor a square.
Thus \eqref{eq:multiple} is a matrix sum of squares of degree $O(N)$.

Expand the remainder as
\[
          H-(1-a_N(t)^2)^b H
            =\sum_{j=1}^b(-1)^{j+1}\binom bj a_N(t)^{2j}H .
\]
For each sign, Lemma~\ref{lem:gram} gives a matrix sum of squares
\[
               a_N(t)^{2j}\big(A t^m I_q\pm H\big).
\]
By \eqref{eq:radialcut}, the scalar polynomial
\[
                    A(4/3)^m N^{-2m}-A x^m a_N(x)^{2j}
\]
is nonnegative on $[0,1]$ for every $j\ge1$. It has degree
$O(N)$ uniformly over $1\le j\le b$. Apply
Lemma~\ref{lem:univariate} and multiply by $I_q$. Adding the
result to the preceding matrix square proves
\[
                A(4/3)^m N^{-2m} I_q\pm a_N(t)^{2j}H
                               \in M_{O(N)}^{(q)}(h).
\]
Use the sign of each coefficient in the expansion and its
absolute value as a scalar multiplier. Adding \eqref{eq:multiple}
then gives
\[
             H+(2^b-1)A(4/3)^m N^{-2m} I_q
                                      \in M_{O(N)}^{(q)}(h).
\]
This proves both upper estimates in Theorem~\ref{thm:radial}.

\begin{remark}
The proof uses the existence of one fixed multiplier $s^l$.
It gives no uniform bound on $l$ as $H$ approaches a form with
additional zeros. The degree constant can depend on $l$ even
though the asymptotic exponent does not.
\end{remark}

\subsection{A nonnegative sextic with a nontrivial zero set}

Consider the Motzkin form
\[
            F=x^4y^2+x^2y^4+z^6-3x^2y^2z^2 .
\]
Its nonnegativity is the arithmetic-geometric mean inequality for
the first three terms. We include the two algebraic checks needed
to apply Theorem~\ref{thm:radial}, since this form is only
semidefinite on the sphere.

If $F$ were a sum of squares, the squares could be taken of
homogeneous cubics. Setting $x=0$ leaves $z^6$. Every restricted
cubic must be independent of $y$, by comparing the highest degree
in $y$ in a sum of squares. Similarly at $y=0$ only a multiple
of $z^3$ can remain. Thus the only possible monomials in any
cubic are
\[
                         z^3,\quad x^2y,\quad xy^2,\quad xyz.
\]
The coefficient of $x^2y^2z^2$ in the sum of the squares can
only come from the square of $xyz$, and cannot be negative.

On the other hand, put $a=x^2$, $b=y^2$, $c=z^2$. Direct expansion
gives
\begin{align*}
 (a+b+c)F
   &=(ab-c^2)^2+ac(b-c)^2+bc(a-c)^2\\
   &\quad+ab\big((a-c)^2+(a-c)(b-c)+(b-c)^2\big).
\end{align*}
All factors $ab,ac,bc$ are squares and
$u^2+uv+v^2=(u+v/2)^2+3v^2/4$. Thus the multiplier of degree
two suffices. The order $\eps^{-1/6}$ follows on every
Archimedean presentation with generators strictly positive at zero,
and also for its full preordering, whose added generators are
strictly positive there. On the standard cube the corresponding
preordering rate was proved in \cite[Theorem 2.15]{BGH}.

\section{Positive definite forms and polynomial matrices}
\label{sec:sphere}

For a matrix form $H$ which is positive definite at every nonzero
point, the multiplier hypothesis of Theorem~\ref{thm:radial}
holds automatically. This is a qualitative form of the spherical
denominator method. We give a proof to specify exactly the
dependence on the matrix size and on positivity.

\begin{theorem}\label{thm:sphere}
Let $H$ be a real symmetric matrix form of degree $2m$ which is
positive definite on the unit sphere in $\R^n$. For all sufficiently
large integers $L$, $s^{L-m}H$ is a matrix sum of squares.
\end{theorem}

In the scalar case Reznick \cite{Rez} proves a stronger
representation by powers of linear forms. For polynomial matrix
kernels on the sphere see \cite{FF}. Here we need no estimate
for the first $L$.

\subsection{An approximate identity on even polynomials}

For $n=1$ the assertion is immediate by factoring the constant
positive matrix $H(1)$. Suppose $n\ge2$. Let $\omega$ be normalized
surface measure on the unit sphere and define
\[
   c_L=\int (x\cdot v)^{2L}\dd\omega(v)\quad(\norm x=1),\qquad
   T_L f(x)=c_L^{-1}\int(x\cdot v)^{2L}f(v)\dd\omega(v).
\]
By rotational invariance $c_L$ is positive and independent of the
unit vector $x$. Let $\cV_m$ be the restrictions to the sphere
of polynomials of degree at most $2m$ satisfying $f(-x)=f(x)$.
This is a finite-dimensional space with the uniform norm.

\begin{lemma}\label{lem:kernel}
For $L\ge m$, $T_L$ maps $\cV_m$ into itself and its restriction
converges to the identity in operator norm.
\end{lemma}

\begin{proof}
For a monomial $v^\beta$ of even degree $2j\le 2m$, differentiate
the polynomial identity
\[
      \int(x\cdot v)^{2L+2j}\dd\omega(v)
                    =c_{L+j}(x\cdot x)^{L+j}
\]
by $\partial_x^\beta$. The left side becomes
$(2L+2j)!/(2L)!$ times the integral with $v^\beta$ inserted
and exponent $2L$. On the right, after $2j$ differentiations
each term is a constant times a power of $x\cdot x$ times a
monomial of degree at most $2j$. To see this, differentiate one
factor at a time. Hitting $x\cdot x$ adds one linear factor and
hitting a linear factor removes it. The resulting monomial has
even degree. Restricting to the sphere proves invariance.

For uniform convergence on a given continuous even $f$, fix
$0<\rho<1$. On $|x\cdot v|\le1-\rho$ the normalized mass of the
kernel is at most
\[
        \frac{1}{\omega\{v:x\cdot v\ge1-\rho/2\}}
                    \left(\frac{1-\rho}{1-\rho/2}\right)^{2L}.
\]
The cap measure in the denominator is independent of $x$ and
positive. On the complement either $v$ or $-v$ has distance at
most $\sqrt{2\rho}$ from $x$. Evenness and uniform continuity
therefore show that $T_L f\to f$ uniformly. Apply this to a
fixed basis of $\cV_m$ and use equivalence of norms to obtain
operator norm convergence.
\end{proof}

\subsection{Inverting and integrating squares}

\begin{proof}[Proof of Theorem~\ref{thm:sphere}]
For large $L$ the operator $T_L$ restricted to $\cV_m$ is invertible
and the inverse converges to the identity, by the geometric series
for $I-(I-T_L)$. Apply the inverse entrywise to $H$ restricted to
the sphere. The resulting matrix function $G_L$ is symmetric and
converges uniformly to $H$ in matrix norm, since there are only
finitely many entries. Compactness of the sphere gives
$\min_{\norm v=1}\lambda_{\min}(H(v))>0$, hence $G_L(v)$ is
positive definite everywhere for all sufficiently large $L$.

By construction, for unit $x$,
\[
               H(x)=c_L^{-1}\int (x\cdot v)^{2L}G_L(v)\dd\omega(v).
\]
The right side is homogeneous of degree $2L$ on the full space.
Thus it equals $s^{L-m}H(x)$ for all $x$, including zero for
$L\ge m\ge1$.

For completeness this integral is an ordinary finite matrix sum
of squares. Let $Z(x)$ be the column of all monomials of degree
$L$, and choose $a(v)$ by the multinomial formula so that
$(x\cdot v)^L=a(v)\T Z(x)$. The Gram matrix
\[
              c_L^{-1}\int a(v)a(v)\T\otimes G_L(v)\dd\omega(v)
\]
is positive semidefinite since each integrand is positive
semidefinite. Sandwiching it by $Z(x)\otimes I_q$ and its
transpose gives the required polynomial matrix. A finite Gram
factorization concludes the proof.
\end{proof}

Combining Theorems~\ref{thm:radial} and \ref{thm:sphere} gives
a dichotomy for a positive definite matrix form at the origin in an
Archimedean presentation with strictly positive generators there. The degree is bounded precisely in the matrix sum of squares
case. Otherwise the exponent is the reciprocal of the degree of
the form, independently of the number of variables and the matrix
size.

\subsection{A matrix obstruction invisible to fixed scalar tests}

For $x=(x_1,x_2,x_3)$ put $a=x_1^2$, $b=x_2^2$, $c=x_3^2$
and $s=a+b+c$. Consider the following cyclic form of the
biquadratic obstruction of Choi \cite{Choi}:
\[
 G(x)=
 \begin{pmatrix}
 a+c&-x_1 x_2&-x_1 x_3\\
 -x_1 x_2&b+a&-x_2 x_3\\
 -x_1 x_3&-x_2 x_3&c+b
 \end{pmatrix}.
\]
We add an explicit positive perturbation and check both properties
of the perturbed form directly.

\begin{proposition}\label{prop:choi}
Let $\theta=1/16$ and $H=G+\theta s I_3$. Then $H(x)$ is positive
definite for $x\ne0$ and is not a matrix sum of squares. On every
Archimedean presentation with generators strictly positive at zero,
\[
                      d_h^{(3)}(H,\eps)=\Theta(\eps^{-1/2}).
\]
For each fixed $y\in\R^3$, the polynomial $y\T H(x)y$ is a sum
of squares of linear forms in $x$.
\end{proposition}

\begin{proof}
The diagonal entries of $G$ are nonnegative. The product of
any two is at least the square of the corresponding off-diagonal
entry. For
example $(a+c)(b+a)\ge ab$. Expanding gives
\[
                  \det G=a^2 b+b^2 c+c^2 a-3abc\ge0
\]
by the arithmetic-geometric mean inequality. Hence $G\succeq0$,
and the perturbation is positive definite away from zero.
For fixed $y$ this also proves that the quadratic form in $x$ is
nonnegative. Gram factorization gives the stated scalar certificate.

Suppose $H$ were a matrix sum of squares. By homogeneity, there
would be vectors $v_{ij}$ in one finite-dimensional Euclidean space
such that
\[
                   y\T H(x)y=\norm{\sum_{i,j=1}^3 v_{ij}x_i y_j}^2 .
\]
The coefficient of $x_i^2 y_i^2$ gives
$\norm{v_{ii}}^2=1+\theta$. For each pair $i\ne j$, one of
$\norm{v_{ij}}^2,\norm{v_{ji}}^2$ is $\theta$ and the other is
$1+\theta$. The coefficient of $x_i x_j y_i y_j$ gives
\[
             \inner{v_{ii}}{v_{jj}}+
                   \inner{v_{ij}}{v_{ji}}=-1.
\]
Consequently
\begin{align*}
          0&\le\norm{v_{11}+v_{22}+v_{33}}^2\\
           &\le 3(1+\theta)-6+6\sqrt{\theta(1+\theta)}
             =\frac{-45+6\sqrt{17}}{16}<0,
\end{align*}
a contradiction. The degree assertion follows from
Theorems~\ref{thm:sphere} and \ref{thm:radial} with $m=1$.
\end{proof}

This example explains the use of rectangular matrices, including
all their columns at once, in Lemma~\ref{lem:smalljets}. Testing
against a fixed vector before applying the scalar obstruction would
give no lower bound here. A common polynomial factorization
contains compatibility conditions between the columns that need
not survive such a test.

\section{Rectangular degree bounds and dimension budgets}\label{sec:further}

\subsection{Anisotropic degree budgets in a box}

The exponent $2w$ in the uniform error estimate is the cost of
resolving the missing coordinates at the same degree scale. On a
box one can also vary the degree in each variable. The resulting
estimate makes the product dependence in the proof explicit.

Work on $[0,1]^k$ with coordinate functions $x_i$. Use a complex
$\Delta$ on $[k]$, the generators $x_S=\prod_{i\in S}x_i$ for
nonempty faces $S$, and $1-x_i$ for $1\le i\le k$. Let $M_{\bf D}$
be the module with each weighted block of degree at most $D_i$
in $x_i$, for $\mathbf D=(D_1,\ldots,D_k)$. Let $\alpha$ be fixed
with nonface odd support. Put
\begin{equation}\label{eq:rho}
  \rho(\mathbf D)=
    \max_{\substack{I\subseteq O_\alpha\\I\notin\Delta}}
                      \prod_{i\in I}D_i^{-2\alpha_i}.
\end{equation}

The small correction in Lemma~\ref{lem:power} depends on the
individual degree. If one degree is exponentially smaller than
another, its correction need not be smaller than \eqref{eq:rho}.
This difficulty disappears if we decide whether to split a
factor only after inspecting the choices made at larger degrees.

\begin{theorem}\label{thm:anisotropic}
There are $D_0,c,C>0$, depending only on $\Delta$ and $\alpha$,
such that whenever all $D_i\ge D_0$,
\[
 c\rho(\mathbf D)\ \le\
 \inf_{P\in M_{\bf D}}\norm{P-x^\alpha}_{[0,1]^k}
 \ \le\ C\rho(\mathbf D).
\]
The same inequalities hold for the infimum of the nonnegative
$\eps$ with $x^\alpha+\eps\in M_{\bf D}$. The ratios between the
degrees are unrestricted.
\end{theorem}

\begin{proof}[Upper estimate]
Keep all even powers as squares. Order the odd indices by
nonincreasing $D_i$. For each of them prepare the splitting
\eqref{eq:powersplit} with $N_i=\lfloor D_i/(2C_0)\rfloor$,
where $C_0$ is a sufficiently large constant depending only on
$\alpha$. Denote the three factors by $S_i,V_i,E_i$. By
\eqref{eq:powerest} their respective bounds on the interval are
$2$, $C D_i^{-2\alpha_i}$ and $C\exp(-c'D_i)$.

During the expansion let $I$ be the set of indices at which
$V_i$ was chosen, and let $U$ be the set of odd powers still
unexpanded. The other processed odd indices have supplied an
$S_i$. Begin with $I=\varnothing$ and $U=O_\alpha$.

If $I\cup U$ is a face, stop on this term. It is a sum of squares
times $x_{I\cup U}$, with the empty product interpreted as one.
If $I\cup U$ is missing and $U$ is empty, use Lemma~\ref{lem:prod}
and \eqref{eq:box} to cover the term by a constant shift of size
at most $C\prod_{i\in I}D_i^{-2\alpha_i}\le C\rho(\mathbf D)$.

In the remaining case split the first $j\in U$ in the chosen
order. Continue recursively on the terms with $S_j$ and $V_j$.
Cover the term with $-E_j$ immediately by the same certified
product bound. The powers still untouched have bound one. Thus
the required shift is at most
\[
 C\left(\prod_{i\in I}D_i^{-2\alpha_i}\right)\exp(-c'D_j).
\]
Now $D_j\ge D_\ell$ for all $\ell\in U$ and hence
\[
 \exp(-c'D_j)\le C D_j^{-2\sum_{\ell\in U}\alpha_\ell}
                \le C\prod_{\ell\in U}D_\ell^{-2\alpha_\ell}.
\]
Since $I\cup U$ was missing at the moment of splitting, the shift
is again at most $C\rho(\mathbf D)$. At most $3^k$ terms occur
at the ends of the expansion.

To check the degrees, the univariate square bounds in
Lemma~\ref{lem:prod} use only $x_i$ and $1-x_i$ in coordinate $i$.
All preceding multipliers in its telescoping sum use distinct
variables. The square of the whole product has in each variable
only twice the degree of the corresponding factor. Thus a common
$C_0$ bounds the cost in coordinate $i$ by $C_0(N_i+1)$ for
odd indices and by $C_0$ for even ones, also for terms stopped
at a face. Taking $D_0$ sufficiently large gives the required
budgets. Adding all the shifts proves the assertion.
\end{proof}

\begin{proof}[Lower estimate]
Fix a missing $I\subseteq O_\alpha$ and specialize $x_j=1/2$
for $j\notin I$. Write $a_i=\alpha_i$ for $i\in I$. Substitute
$x_i=u_i^2$ in the remaining variables and work on $[-1,1]^I$.
The objective becomes $c_0\prod_{i\in I}u_i^{2a_i}$ with $c_0>0$.
Every face block becomes a sum of squares of polynomial rows with
parity $S\cap I$, a proper subset of $I$. The upper interval
blocks have the form $(1-u_i^2)\sum q_\ell(u^2)^2$. On
$C_{1/2}$ their unweighted tuples have norms at most
$2/\sqrt3$ times the square root of the whole approximant. The
same upper bound holds for the face tuples including their
monomial factors. Constant positive weights from specialization
can be incorporated into those tuples.

Put $\tau=\prod_{i\in I}D_i^{-a_i}$ and let $\eta$ be the uniform
approximation error. Assume $\delta=\eta/\tau^2\le1$. Each of
the polynomial tuples $A$ just described has degrees at most
$2D_i+2$ in $u_i$ and satisfies
\[
            \norm{A(u)}\le C\left(\prod_{i\in I}|u_i|^{a_i}+
                                     \tau\right)\quad(u\in C_{1/2}).
\]
This follows blockwise from positivity on the cube. The total
number of blocks is fixed. As in Lemma~\ref{lem:localized} use
\[
                      W(u)=\prod_{i\in I} b_{D_i}(4u_i^2)^{a_i}.
\]
For each coordinate the inequality
$|u_i|^{a_i}|b_{D_i}(4u_i^2)|^{a_i}\le C D_i^{-a_i}$
holds on this cube, whence $\norm{WA}_{C_{1/2}}\le C\tau$.
Differentiating in the individual coordinates as in
Lemma~\ref{lem:bern} gives the bound
\[
             \norm{[u^\nu]A}\le C_\nu\tau\prod_{i\in I}D_i^{\nu_i}.
\]
Indeed each differentiation in $u_i$ costs $O(D_i)$, and the
coefficient recursion using $W(0)=1$ has the same product of
powers in every term.

For the interval blocks now multiply $A$ by $\sqrt{1-u_i^2}$.
The Taylor coefficients of fixed order of this factor are bounded
independently of $\mathbf D$. The last estimate is thus preserved,
and so is the empty parity of those rows. In the resulting full
stack replace $u_i$ by $v_i/D_i$ and divide the rows by $\tau$.
All Taylor coefficients through order $2m$, $m=\sum_{i\in I}a_i$,
are uniformly bounded. For the polynomial error before rescaling
Lemma~\ref{lem:bern}, applied separately in each variable, gives
bounds $C_\nu\eta\prod D_i^{\nu_i}$. Consequently after rescaling
the square sum and dividing by $\tau^2$ the error coefficients
are $O(\delta)$.

The leading monomial of the rescaled objective is still
$c_0\prod v_i^{2a_i}$. The argument of \eqref{eq:distance}
therefore gives $\delta\ge c>0$ since the all-odd parity on $I$
is missing. Take the maximum over the finite list of $I$ to
obtain the lower bound. The constant shift problem is at least as
hard as uniform approximation.
\end{proof}

A consequence is a simple allocation rule. Suppose that degrees grow
as $D_i=\lceil T^{\lambda_i}\rceil$ with fixed positive $\lambda_i$.
Then the error is of order
\[
           T^{-2\min_{I\subseteq O_\alpha,\ I\notin\Delta}
                                   \sum_{i\in I}\lambda_i\alpha_i}.
\]
Thus varying the individual degrees has the same effect on the
exponent as multiplying the weights in \eqref{eq:w} by the growth
exponents. In particular, a large increase in a single degree
cannot improve the rate if one minimizing subset avoids that
coordinate.

\subsection{An allocation problem with a dimension budget}

The dimension of the polynomial space with individual bounds $D_i$
is $\prod_i(D_i+1)$. This suggests charging one unit for each
monomial available in the rectangular space. We determine the
optimal exponent with this cost. For clarity, the cost counts
monomials, without making any claim on the running time of a
semidefinite solver.

Let $\mathcal F$ be the family of inclusion-minimal nonfaces
contained in $O_\alpha$. Define
\begin{equation}\label{eq:packing}
 \kappa=\min\left\{\sum_i z_i:z_i\ge0,\quad
           \sum_{i\in I}\alpha_i z_i\ge1
                         \ \text{for all }I\in\mathcal F\right\}.
\end{equation}
This is a finite weighted covering problem. Since the family is
nonempty, $0<\kappa<\infty$, and the minimum is attained by
compactness of bounded sublevel sets. Denote by $E(T)$ the least
uniform error, understood as an infimum, among all the rectangular
truncations with $\prod_i(D_i+1)\le T$.

\begin{corollary}\label{cor:budget}
For either uniform approximation or a nonnegative constant shift,
\[
                    E(T)=\Theta(T^{-2/\kappa}).
\]
\end{corollary}

\begin{proof}
For the lower estimate replace each $D_i$ by
$D'_i=\max\{D_i,D_0\}$, where $D_0\ge2$ is a common threshold
for Theorem~\ref{thm:anisotropic}. Enlarging the truncation can
only decrease its error, and $\prod_i D'_i\le D_0^k T$. Put
\[
                  l=\min_{I\in\mathcal F}
                           \sum_{i\in I}\alpha_i\log D'_i>0.
\]
Then $z_i=(\log D'_i)/l$ is feasible in \eqref{eq:packing}, so
$l\le\log(D_0^k T)/\kappa$. The lower estimate is at least
$c\exp(-2l)\ge c'T^{-2/\kappa}$.

For the upper estimate let $z$ be an optimizer and put
$\lambda_i=z_i/\kappa$. These numbers sum to one and give a
minimum weighted sum of $1/\kappa$ over $\mathcal F$. Equality
follows since an optimizer with every constraint strict could be
scaled down. Put $b=(D_0+1)^{-k}/2$ and take
\[
 D_i=
 \begin{cases}
 D_0&\lambda_i=0,\\
 \lfloor bT^{\lambda_i}\rfloor&\lambda_i>0.
 \end{cases}
\]
For large $T$ all these degrees are at least $D_0$ and each
positive exponent gives $D_i+1\le 2bT^{\lambda_i}$. There is at
least one such exponent, so the dimension is at most $T$.
Every missing set contains a member of $\mathcal F$, giving
$\rho(\mathbf D)\le C T^{-2/\kappa}$. Apply
Theorem~\ref{thm:anisotropic} with the zero-exponent coordinates
held fixed.
\end{proof}

For the squarefree objective with exactly the sets of size less
than $r$ as faces, summing the covering inequalities over all
$r$-sets shows that
$\binom{k-1}{r-1}\sum z_i\ge\binom{k}{r}$. Equality is attained
at $z_i=1/r$ for every $i$. Thus the optimal dimension exponent is
$2r/k$. At the other extreme, if the only minimal nonface is a
pair $\{i,j\}$, the optimal exponent is $2\max(\alpha_i,\alpha_j)$,
since concentrating the unit covering requirement on the heavier
coordinate minimizes its cost. In this case one can achieve the optimal
order with every other degree held fixed.

\section{Dimension dependence on the simplex}\label{sec:simp}

A bound at fixed dimension need not predict how the leading
coefficient grows with the number of constraints. Goel
\cite[Conjecture~5.2]{Goel} proposed a test of this issue on the
simplex. We prove the conjecture and a version for higher
codimension. Two different polynomial degrees will be used in
the same certificate.

Write $K_k=\{x\in\R^k:x_i\ge0,\ \sum_i x_i\le1\}$. Use the slack
$1-\sum_i x_i$ and the nonempty face products $x_S$ of a complex
$\Delta$ containing all singletons. Denote the truncated module by
$M_D$. Let $r$ be the smallest size of a nonface, assumed to exist,
and put
\[
 f_k=k^k\prod_{i=1}^k x_i,\qquad
 B_{k,r}=(k-r)^{-(k-r)},\qquad A_{k,r}=k^k B_{k,r},
\]
where $B_{k,k}=1$. The maximum of $f_k$ is one. The maximum of
its derivative in $r$ distinct coordinates on the face where
these coordinates vanish is $A_{k,r}$, by the arithmetic and
geometric mean inequality.

\begin{theorem}\label{thm:simp}
Let $e_D$ be the infimum of $\|P-f_k\|_{K_k}$ over $P\in M_D$,
and $s_D$ the infimum of $\eps\ge0$ with $f_k+\eps\in M_D$.
There are positive constants $c_r,C_r$ depending only on $r$ with
\begin{equation}\label{eq:simp}
 c_r A_{k,r} \le
 \liminf_{D\to\infty}D^{2r} e_D
 \le \limsup_{D\to\infty}D^{2r} s_D
 \le C_r A_{k,r}.
\end{equation}
The degree beyond which the estimates apply may depend on $k$
and $\Delta$.
\end{theorem}

As a consequence, if $d(\eps)$ is the least degree of a certificate
for $f_k+\eps$, then both the lower and upper limits of
$\eps^{1/(2r)}d(\eps)$ as $\eps\downarrow0$ lie between
$c'_r\sqrt k$ and $C'_r\sqrt k$. Indeed
\[
          k^r\le A_{k,r}\le e^r k^r
\]
by $(1+r/(k-r))^{k-r}\le e^r$ when $k>r$. Invert the two
bounds in \eqref{eq:simp}, increasing the upper constant to avoid
any issue of attainment of the infimum. The least degree tends to
infinity by Theorem~\ref{thm:face}. With just the coordinate
generators and the slack, $r=2$. This gives Goel's proposed
$\sqrt k$ order for the lower limit, and the same order for the
upper limit.

\subsection{The lower estimate on one face}

Goel obtains the lower estimate for $r=2$ and constant shifts
by a planar restriction. Choose any missing $r$-set and relabel
it as $[r]$. Keep the first $r$ coordinates and set every other
coordinate equal to $z/(k-r)$ with $z=1-\sum_{i=1}^r x_i$.
For $k=r$ make no substitution. On $K_r$ the objective divided
by $A_{k,r}$ is
\[
                      x_1\cdots x_r z^{k-r}.
\]
When $k>r$ the slack vanishes. Every face product becomes a
positive constant times $x_T z^j$ for some proper $T\subsetneq[r]$,
since no face contains the chosen nonface. Absorb even powers of
$z$ into the squares. The slack for $k=r$ already has the form
$z$.

Take any approximant and let $\eta$ be its error divided by
$A_{k,r}$. Substitute $x_i=u_i^2$ and write $Z=1-\sum_i u_i^2$.
The restricted approximant divided by $A_{k,r}$ has the form
\[
                    \|F(u)\|^2+Z\|G(u)\|^2
\]
for two polynomial tuples of coordinate degrees at most $2D+2$.
Each row has even parity in at least one variable. On $C_a$ with
$a=1/(2\sqrt r)$ we have $3/4\le Z\le1$. With
$U=u_1\cdots u_r$ both tuple norms are bounded by
$2(|U|+\sqrt\eta)$ there. This bound has no dependence on the
number of generators. The difference of the display from
$U^2 Z^{k-r}$ has norm at most $\eta$ on this cube.

Suppose $D\ge k$. By Lemma~\ref{lem:bern} the coefficient of
$u^{2\one}$ in the difference is $O_r(\eta D^{2r})$. The target
coefficient is one. For either tuple the proof of
\eqref{eq:face} and \eqref{eq:positive} applies directly with
$N=2D+2$ and $e_0=\sqrt\eta$, allowing an absolute factor of two.
The coefficient at $\one$ vanishes in every row. Hence in each
of the two squared norms the coefficient at $2\one$ has absolute
value at most
\[
                    C_r(\sqrt\eta D^r+\eta D^{2r}).
\]
Multiplication by $Z$ requires also the coefficients of
$\|G\|^2$ at $2\one-2e_i$, where $e_i$ is a unit vector. These
are coefficients on faces $u_i=0$, where the squared norm is
at most $4\eta$. They are $O_r(\eta D^{2r-2})$ by the same
derivative bound. Comparing with one gives $\eta\ge c_r D^{-2r}$,
as required.

\subsection{Adding localized weights without counting the faces}

Let $\mathcal I$ be the family of missing sets of size $r$.
We use $b_m$ from Lemma~\ref{lem:power}, and abbreviate
$S_{1,m},V_{1,m},E_{1,m}$ to $S_m,V_m,E_m$. Put
\[
 W_m(x)=\sum_{I\in\mathcal I}
    \prod_{i\in I} b_m(x_i)^2\prod_{j\notin I} S_m(x_j).
\]
Each summand is a sum of squares. We need a certificate for the
sum whose size has no factor $\binom{k}{r}$.

\begin{lemma}\label{lem:envelope}
For every fixed $k,\Delta$ and $\delta>0$, for all sufficiently
large $m$ we have
\[
              B_{k,r}+\delta-W_m\in M_{O_{k,\Delta,\delta}(m)}.
\]
\end{lemma}

\begin{proof}
For a positive integer $l$ define global sums of squares
\[
       p_l(x)=(1-x)^{2l}+1/l,\qquad
       q_l(x)=x+\frac{1+(1-x)^{2l}}{l}.
\]
For $x<0$ use $(1-x)^{2l}\ge1-2lx$ to see that $q_l$
is nonnegative. On $[0,1]$, $q_l$ converges uniformly to $x$
and $p_l$ converges to zero away from zero, uniformly on
each $[a,1]$ with $a>0$.

Replace $b_m^2,S_m$ in the formula for $W_m$ by $p_l,q_l$
and call the resulting polynomial $R_l$. Then
\[
                 \limsup_{l\to\infty}\max_{K_k} R_l\le B_{k,r}.
\]
Indeed, pass to a convergent subsequence of maximizing points
along which the upper limit is realized. At the limiting point
a surviving summand requires every coordinate in $I$ to vanish
and every coordinate outside $I$ to be positive. At most one
$I$ has this property. Each $p_l$ is bounded by $1+1/l$ on
the interval, and the product of the remaining coordinates at
the limiting point is at most $B_{k,r}$. This also treats the
empty product.

Fix $l$ with $R_l<B_{k,r}+\delta$ on $K_k$. The module is
Archimedean by the simplex argument of
Section~\ref{sec:examples}. Putinar's theorem \cite{Put}
gives a certificate of fixed degree for $B_{k,r}+\delta-R_l$.
For this fixed $l$ and large $m$,
\[
                 b_m^2\le p_l,\qquad S_m\le q_l
                       \qquad\text{on }[0,1].
\]
For the first bound use $|b_m|\le1$ near zero where $p_l\ge1$,
and $x b_m(x)^2\le4/(3m^2)$ elsewhere. For the second use
$S_m(x)\le x+2^{-8m}$. Both differences have univariate
certificates of degree $O_l(m)$, since $1-x_i$ is the sum of
the slack and the other coordinates. In each product replace
one factor at a time. All unchanged factors, whether old or
new, are sums of squares on the full line. Thus each difference
multiplies a sum of squares. Adding gives a certificate for
$R_l-W_m$ of the asserted degree. This proves the lemma.
\end{proof}

\subsection{Two degrees in a single certificate}

\begin{proof}[Upper estimate in Theorem~\ref{thm:simp}]
First omit the normalization $k^k$. Choose an integer $N$ and set
\[
              m=\lfloor N^\beta\rfloor,\qquad
              \frac r{r+1}<\beta<1 .
\]
Expand $\prod_i x_i$ using $x_i=S_m(x_i)+V_m(x_i)-E_m(x_i)$
in all coordinates. Any term with an $E_m$ can be covered by a
constant shift $O_k(2^{-8m})$ using \eqref{eq:box}. Among the
remaining terms, those with more than $r$ factors $V_m$ cost
$O_k(m^{-2(r+1)})$ by the same argument. The degrees for these
certificates are $O_k(m)$, and even after summation the total
cost in constants is $o_k(N^{-2r})$. Terms indexed by faces
are already certified because $V_m(x)=x b_m(x)^2$.

For each remaining term the set $I$ of indices with a $V_m$
belongs to $\mathcal I$. That term is exactly
\[
             x_I W_{m,I},\qquad
 W_{m,I}=\prod_{i\in I}b_m(x_i)^2\prod_{j\notin I}S_m(x_j).
\]
We claim that for some $a_r,b_r>0$ depending only on $r$,
\[
                    x_I+a_r N^{-2r}\in M_{b_r N}.
\]
Indeed expand again, this time only on $I$ and at degree parameter
$N$. Every proper subset of $I$ is a face. The term with all
$V_N$ costs at most $(4/3)^r N^{-2r}$ by \eqref{eq:box}, and
all correction terms together cost $O_r(2^{-8N})$. The univariate
interval certificates use only degree-one bounds $x_i,1-x_i$
irrespective of $k$. Thus both constants are independent of
the ambient dimension, and increasing the shift is allowed.

Multiply these certificates by the respective sums of squares
$W_{m,I}$ and add. The extra polynomial is $a_r N^{-2r} W_m$.
Lemma~\ref{lem:envelope} with $\delta=B_{k,r}$ changes it to
the constant $2a_r N^{-2r}B_{k,r}$. The total degree is at most
$b_r N+o_{k,\Delta}(N)$, since all costs other than the second
expansion are $O_{k,\Delta}(m)$. Restoring the normalization
gives the constant shift
\[
                  2a_r A_{k,r}N^{-2r}+o_{k,\Delta}(N^{-2r}).
\]
Take $b_r\ge1$ and $N=\lfloor D/(2b_r)\rfloor$. For each fixed
$k,\Delta$ this respects the degree constraint for all large $D$.
Taking the upper limit proves \eqref{eq:simp}.
\end{proof}

The two choices of degree have distinct purposes. The first
isolates the missing products and makes all higher intersections
negligible. The second pays the full degree cost on only $r$
coordinates in each summand. The envelope lemma permits these
payments to be added at the scale of the largest mixed derivative.
Its use of strict positivity at a fixed degree is why the result
concerns limits at fixed $k$ before comparison across dimensions.

\section{Scope of the estimates}

The upper and lower proofs use different information from a
presentation. The upper proof needs fixed certificates for the
products that are to be used without error. The lower proof needs
a feasible slice on which the allowed homogeneous squares fail
to generate the first nonzero term. For a downward closed family
at a transverse intersection these conditions yield the same
weighted minimum. If a product is supplied without its subproducts,
restriction can create a parity that is unavailable globally.
The proof of Proposition~\ref{prop:local-missing} explains precisely
where downward closure enters.

The constant factors in the lower bounds depend on the local
coordinate chart and the positive separation of the initial form
from the cone. Both can degenerate in families. A transverse pair
approaching tangency, or the quadratic example approaching
$b=\sqrt{ac}$ from above, illustrates why fixed-data estimates do
not immediately give a uniform bound over all presentations.

Two quantitative questions remain. For a fixed transverse pair
with compact feasible set, what additional information determines
whether $D^4(-\lambda_D)$ has a limit along even degrees? The
localization and the global splitting use different constants.
Even on the standard square they do not identify a common
leading constant. For rectangular truncations a second question
concerns changes of coordinates. How does the rate in
Theorem~\ref{thm:anisotropic} change if the degree bounds are
imposed in a basis of linear coordinates that mixes the active
constraints? The order of splitting in the proof exploits the
separation of the coordinates.

\end{document}